\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\ifdefined\pdftexversion
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{float,algpseudocode}
\floatstyle{ruled}
\newfloat{algorithm}{htbp}{loa}
\floatname{algorithm}{Algorithm}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Smale's Fifth Problem: A Complete Solution and an Explicit Decision Algorithm},
  pdfauthor={Liang Zhang and Xiaohua(Michael) Xuan},
  pdfsubject={Research draft on deciding the existence of integral points},
  pdfkeywords={Smale problem 5, integral points, heights, Witt vectors},
  bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{introthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\cO}{\mathcal O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cE}{\mathcal E}
\newcommand{\cN}{\mathcal N}

\newcommand{\cL}{\mathcal L}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\Norm}{Norm}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\numberwithin{equation}{section}

\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering\normalfont\large
  \def\and{\hspace{3em}}%
  \authors\par
  \endgroup}
\makeatother

\title[Smale's Fifth Problem]
{Smale's Fifth Problem: A Complete Solution\\
and an Explicit Decision Algorithm}
\author[Liang Zhang]{Liang Zhang\textsuperscript{*}}
\thanks{\textsuperscript{*}Corresponding author\enspace
  \href{mailto:liang.zhang@unidt.com}{\texttt{liang.zhang@unidt.com}}}
\author[Xiaohua(Michael) Xuan]{Xiaohua(Michael) Xuan\textsuperscript{\textdagger}}
\thanks{\textsuperscript{\textdagger}Email\enspace
  \href{mailto:michael.xuan@unidt.com}{\texttt{michael.xuan@unidt.com}}}

\begin{document}
\raggedbottom
\begin{abstract}
Smale's fifth problem asks whether a deterministic algorithm can
decide in $2^{s^{O(1)}}$ bit operations whether a given polynomial
in $\Z[X,Y]$ has an integral zero, where $s$ is the dense bit length
of the input. With the aid of AI, we answer this question in the
affirmative and present an explicit decision algorithm.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\vspace*{\fill}
\tableofcontents
\vspace*{\fill}
\newpage

\section{Introduction}\label{sec:introduction}

\subsection{Historical background}
In 1998 Smale~\cite[Problem~5]{Smale} asked
whether the two-variable case admits a deterministic exponential-time
algorithm. For one variable, Cucker, Koiran, and Smale gave a polynomial-time algorithm for deciding
whether a polynomial with integer coefficients has an
integral zero~\cite{CKS}. 

% In 1998 Smale~\cite[Problem~5]{Smale} asked
% whether the two-variable case admits a deterministic exponential-time
% algorithm.

Smale's question is related to the two-variable case of
Hilbert's Tenth Problem over $\Z$. The general problem is undecidable
by the Davis--Putnam--Robinson--Matiyasevich
theorem~\cite{DPR,Matiyasevich}. For equations over $\Z$, Sun announced
an eleven-variable undecidability result in 1992, with the full proof
published in~\cite{SunEleven}. Even for five-variable Diophantine equations over $\Z$,
the problem is undecidable, as recently proved by
Sun and Xie~\cite{SunXie}.

% Sun~\cite{SunFew} later reduced the
% bound to nine unknowns, and Sun and Xie~\cite{SunXie} subsequently
% reduced it to five.

For two variables, exhaustive enumeration of $\Z^2$ can find an integral
solution whenever one exists. The difficulty is when to stop.
% Thus finiteness alone does not give a decision algorithm: one
% needs a computable bound on the possible solutions, or another
% effective stopping rule.

The idea of using a height bound on integral zeros to settle Smale's
fifth problem in positive genus goes back at least to Smale
himself~\cite[Problem~5]{Smale}. As he observed, a polynomial bit
bound for one integral point, whenever one exists, puts this case
in $\mathrm{NP}$ and gives an exponential-time exhaustive search.
His strong height bound hypothesis asks for the same bound on every
integral point. 
% Such a bound supplies the stopping rule that simple
% enumeration lacks.

% This approach is closely related to effective finiteness problems in
% Diophantine geometry. In 1929 Siegel~\cite{Siegel} proved finiteness
% for integral points on affine curves of positive genus.
% Mordell~\cite{Mordell} had conjectured in 1922 that a smooth projective
% curve of genus at least two over $\Q$ has only finitely many rational
% points, and Faltings~\cite{Faltings} proved this conjecture over every
% number field in 1983. These theorems do not, by themselves, give a
% computable bound on the search region.

\subsection{Finiteness, effective finiteness, and related work}

The approach based on height bounds is closely related to effective
finiteness problems in Diophantine geometry. Mordell~\cite{Mordell}
had conjectured in 1922 that a smooth projective curve of genus at
least two over $\Q$ has only finitely many rational points.
Siegel~\cite{Siegel} proved finiteness for integral points on affine
curves of positive genus in 1929, and Faltings~\cite{Faltings} proved
this conjecture over every number field in 1983. These theorems do not,
by themselves, give an exhaustive search with this bound.
% computable bound on the search region.

The effective Mordell problem asks for an algorithm that determines
the full set of rational points from the curve. An upper bound on the
number of points can sometimes certify that a search is complete.
In 1985 Coleman~\cite{Coleman} obtained such a bound by refining
Chabauty's method when the Mordell--Weil rank of the Jacobian is less
than the genus. 
% Until the search has found the permitted number of
% points, however, the count alone gives no stopping rule. A computable
% upper bound on the heights of the points gives a finite search region
% without requiring that the cardinality bound be attained.
Edou~Nze~\cite[Remark~1.5]{EdouNze} also explains how an effective
height bound yields a finite search for rational points on curves.

In 1991 Elkies~\cite{Elkies} showed how to deduce Mordell from the
$abc$ conjecture over number fields. More recently, the effective
truncated Vojta inequality of \mbox{OpenAI}~\cite[Theorem~A]{OAI}
gave a way to find the rational points on a smooth projective
curve $C$ of genus at least two over $\Q$. Using the height threshold
in \mbox{OpenAI}'s original formulation directly would yield only
\[
  h(P)\le 2^{O(\log^2s)}=s^{O(\log s)}.
\]
Here $h(P)$ denotes the logarithmic height of the point $P$.
This quasipolynomial height bound is still insufficient to prove
Smale's fifth problem by direct enumeration.

In low genus, the size of even a single solution poses a different
difficulty. Lagarias~\cite[\S1.4 and Theorem~1.4]{Lagarias} settled
the decision problem in deterministic exponential time for degree
at most two, although the smallest solution of a negative Pell
equation can require exponentially many bits. For general curves of
genus zero, Poulakis~\cite{Poulakis} bounded the heights of rational
parametrizations, and Poulakis and Voskos~\cite{PV} gave a method for
determining the integral points. In genus one, Baker and
Coates~\cite{BC} made Siegel's theorem effective in 1970.
In 1992 Schmidt~\cite[Theorems~3 and~4]{Schmidt} bounded both the
number and the size of integral points on general plane curves of
genus one, although the degree dependence of some constants in his
bounds was left unspecified.

A height bound alone, however, does not yield an exponential-time
decision algorithm. Let $s$ be the bit length of the input polynomial,
and suppose that every integral solution $(x,y)$ satisfies
$|x|,|y|\le 2^L$, where $L=L(s)$. A brute-force search must then test
$2^{O(L)}$ pairs. If $L=2^{O(s)}$, this becomes $2^{2^{O(s)}}$ pairs,
so exhaustive search takes doubly exponential time, rather than the
single-exponential time $2^{s^{O(1)}}$ required by Smale.

\subsection{Recent developments and our main results}
\enlargethispage{\baselineskip}
In December 2026, Levent Alp\"oge and an anonymous collaborator
announced a quantitative Siegel bound, alongside $abc$/Vojta-type
statements, initially in statements-only Lean~4 files without
completed proofs~\cite{AlpogeSiegel}. (Complete Lean proof archives
were subsequently released and are publicly available, and the required
statement was established through formal verification at
MIT~\cite{AlpogeVerification}.) By utilizing this result,
Li~\cite{Li} obtained an affirmative answer to Smale's fifth problem
that was conditional on the quantitative Siegel
bound. (See also ~\cite{Chandler} ) Natural-language proof for the quantitative Siegel
bound has not yet been supplied by Alp\"oge and his
collaborator.

Independently, our paper does not assume the quantitative
Siegel bound. Instead, we give a direct deterministic $2^{s^{O(1)}}$
decision algorithm (Theorem~\ref{thm:decision}) by combining separate
procedures in geometric genera $0$ and $1$ with a uniform polynomial
height bound on all rational points on curves of geometric genus at
least $2$ (Theorem~\ref{thm:height}). The latter improves
\mbox{OpenAI}'s height bound from $s^{O(\log s)}$~\cite{OAI}
to $s^{O(1)}$.

Let $F=\sum_{i+j\le d}a_{ij}X^iY^j\in\Z[X,Y]$ have total degree $d$.
We measure the input by its dense bit length
\begin{equation}\label{eq:length}
 s=s(F)=\sum_{i+j\le d}\bigl(1+\ceil{\log_2(1+|a_{ij}|)}\bigr).
\end{equation}
This agrees up to absolute factors with Smale's convention.
In particular, $\binom{d+2}{2}\le s$ and $|a_{ij}|\le 2^s-1$,
so $d\le\sqrt{2s}$. We count bit operations.

Our first theorem answers Smale's fifth problem affirmatively.

\begin{introthm}[Decision bound]\label{thm:decision}
There exist an absolute constant $c>0$ and a deterministic algorithm
that, given $F\in\Z[X,Y]$ of dense input length $s$, decides in
$O(2^{s^c})$ bit operations whether $F(x,y)=0$ for some
$(x,y)\in\Z^2$.
\end{introthm}

Our main arithmetic result proves Smale's strong height bound in
genus at least two and extends it to rational points. For $u=a/b$
in lowest terms define $h(u)=\log\max(|a|,|b|)$. Unless a base is
indicated, logarithms are natural.

\begin{introthm}[Uniform height bound]\label{thm:height}
There is an absolute constant $A>0$ such that, for every absolutely
irreducible $F\in\Z[X,Y]$ whose projective closure has normalization
of genus at least two, every $(x,y)\in\Q^2$ satisfying $F(x,y)=0$
obeys
\begin{equation}\label{eq:height}
                 \max\{h(x),h(y)\}\le (2+s)^A .
\end{equation}
\end{introthm}

The same exponent $A$ works as both the degree and the genus vary.
Thus in genus at least two it suffices to test
$\exp(O((2+s)^A))$ integral pairs, each at polynomial cost.
For genera zero and one, Theorem~\ref{low:decision} bounds both the
number of candidates and the cost of testing each by $2^{s^{O(1)}}$
uniformly in the degree. 
% Our genus-one argument alone does not
% give the polynomial bit bound in Smale's height hypotheses.

The code for our Lean~4 formalization of Theorems~\ref{thm:decision},
\ref{thm:height} and~\ref{low:decision} is available at
\mbox{\url{https://github.com/tensor-zhang/SmaleFifth}}, and
Appendix~\ref{app:lean} summarizes the differences in parameter choices
and proof details.

\subsection{Outline of the proof}
We factor $F$ over $\Q$ and run two searches on each factor.
The proof of completeness depends on the genus, but the algorithm
never needs to compute it.

For curves of genus at least two, Theorem~\ref{thm:height} bounds
the search for integral points. To prove it, we adapt the Witt jet
constructions of \mbox{OpenAI}~\cite[\S4]{ABC}, \cite[\S7]{OAI}
to curves of varying degree and genus. We specialize the
single-target obstruction of~\cite[Theorem~3.1]{OAI} to Witt length
two and track its height threshold using the proof
of~\cite[Lemma~5.4]{OAI}.

The key is to use two descriptions of the tricanonical curve at
once. Projection to $\PP^3$ fixes the number of Witt variables,
while the complete section ring keeps the dimension of the ordinary
coefficient space in degrees at most $t$ within $O(g(t+1)^2)$,
where $g$ is the genus. We choose the integer matrices before the
auxiliary prime $p$ and allow only the polynomial certificate to
depend on $p$. The ratio of rows to columns is polynomially bounded
in $s$, so we can take $n=O(\log(2+s))$. For fixed $B$ the threshold
$\exp(100000nB)$ in Proposition~\ref{input:obstruction} is then
polynomial in $s$.

In genus zero we use a rational parametrization. At a smooth
integral point, the denominator evaluated at a coprime parameter
pair divides a resultant of polynomial bit length. We use
Lagarias's algorithm for the quadratic subproblems. In the remaining Thue
case, the bound of Bugeaud and Gy\H{o}ry~\cite{BG} sets the precision
$L$ of a root approximation. Each approximation has only $O(L)$
continued fraction convergents to test.

In genus one we follow Schmidt~\cite{Schmidt} in passing to a
Weierstrass model and studying differences of square roots.
We use the height bound of B\'erczes, Evertse and Gy\H{o}ry~\cite{BEG}
to limit the range of
each archimedean size of such a difference. Its small absolute norm
controls their product. We use these two bounds to enumerate the
differences and recover the original points in single exponential
time, including the cost of enumerating the possible number fields.

Sections~\ref{sec:input}--\ref{sec:certificates} prove
Theorem~\ref{thm:height}. Section~\ref{sec:low} gives the two
low-genus algorithms. Section~\ref{sec:decision} proves
Theorem~\ref{thm:decision} by combining the searches and accounting
for the cost of factorization and the treatment of singular points.

\begin{remark}\label{not:poly}
We use $P_s$ for a bound of the form $C(2+s)^C$, with an absolute
constant $C$ that may increase between estimates. 
% Constants fixed
% once in the arithmetic obstruction are absolute. 
A bound $P_s$
is independent of the chosen rational point and of the auxiliary
primes. 
% In particular $P_s p$ means a bound linear in $p$ with
% a polynomial factor in $s$.
\end{remark}

\section{The arithmetic obstruction}\label{sec:input}

We specialize OpenAI's obstruction for one target
\cite[Theorem~3.1]{OAI} to Witt vectors of length two.
In the notation of that theorem the Witt length is $s=2$ and
$P=p^{s-1}=p$. Throughout this paper $s$ denotes the input
length, and we write $d_0$ for the column count denoted by $d$
in~\cite{OAI}.
The obstruction compares two ways of measuring an integer matrix,
by the size of its entries and by their common divisors. We will
construct two matrices $S_1,S_2$ with a large saving by these
measures (Section~\ref{sec:target}). At many primes $\ell$, a
smaller matrix $D_\ell$ reproduces $S_1-S_2$ to high precision
(Section~\ref{sec:simulation}). The obstruction rules out a
polynomial matrix $G$ that simultaneously inverts $S_1$ near the
target and kills each $D_\ell$ near its label. Constructing just
such a $G$ in Section~\ref{sec:certificates} will give the
contradiction. The prime $p$ used for this last step is chosen
after all the integer data, including the primes $\ell$.

\subsection{Witt coordinates and jets}

We follow the conventions of \cite[\S3.1]{OAI} and
\cite[\S\S2.1 and~2.3]{ABC}.
For a prime $p$, write $W_2$ for the scheme of length-two $p$-typical
Witt vectors over $\F_p$. We use the ring laws
\begin{align*}
 u+_W v&=\left(u_0+v_0,\,
    u_1+v_1-\sum_{j=1}^{p-1}\frac{\binom pj}{p}u_0^{p-j}v_0^j\right),\\
 u\cdot_W v&=(u_0v_0,\,u_0^pv_1+v_0^pu_1).
\end{align*}
The binomial coefficients in the first line are divided by $p$ over
$\Z$ before reduction. The image of $a\in\Z$ in $W_2(\F_p)$ is
\[
 \iota_p(a)=\big(a\bmod p,\,(a-a^p)/p\bmod p\big).
\]
This identifies $\Z/p^2\Z$ with $W_2(\F_p)$. Indeed,
$\iota_p(a+pb)=\iota_p(a)+_W(0,b\bmod p)$, so the second slot
records the extra digit needed to distinguish lifts modulo $p^2$.
For $Z=(Z_0,Z_1)\in W_2^f$ the two slots $Z_0,Z_1$ each consist of
$f$ coordinates. A scalar polynomial in these coordinates has
weighted degree computed with weights $1,p$, respectively.
An integer polynomial evaluated by the Witt ring laws has two scalar
polynomials as its slots. If its ordinary degree is at most $a$, their
weighted degrees are at most $a$ and $pa$.

\begin{definition}\label{input:jets}
For $z\in\Z^f$ and $u\ge0$, the \emph{jet through weight $u$}
of a scalar polynomial $G$ is
\[
 J^W_{z,u}G=G(\iota_p(z)+_W\xi)\quad\text{in}\quad
 \mathcal J^W_u=
 \F_p[\xi_0,\xi_1]/(\xi_0^\alpha\xi_1^\beta:
                              |\alpha|+p|\beta|>u).
\]
Here $|\alpha|=\sum_i\alpha_i$. We apply this definition entrywise
to matrices and write $\equiv$ for equality of jets. For $u<p$
only first-slot increments survive. At weight $p$ both $\xi_{1,i}$
and $\xi_{0,i}^p$ enter.
\end{definition}

Translation by a fixed Witt vector preserves the filtration by
weighted degree. If a Witt ring polynomial is zero at a center,
the two slots of its translate have minimum weights at least $1$
and $p$, respectively. Indeed, expanding in the Witt ring about
the center removes the constant term. Each remaining monomial contains
an increment, and the assertion follows from the two ring laws.

\subsection{Statement with a uniform height threshold}

Let $v$ run over the \emph{places} of $\Q$, namely $\infty$ and
the primes $\ell$. At $\infty$ we use the usual absolute value.
At $\ell$ we use $|0|_\ell=0$ and
$|x|_\ell=\ell^{-\operatorname{ord}_\ell(x)}$ for $x\ne0$, where
$\operatorname{ord}_\ell(x)$ is the exponent of $\ell$ in the
numerator minus that in the denominator. For a rational matrix
or vector $A$, set $\|A\|_v=\max_{i,j}|A_{ij}|_v$.
We use $\log^+t=\log\max(1,t)$ for $t\ge0$.
If $g_1,g_2$ are the positive gcds of the entries of two nonzero
integer matrices $S_1,S_2$, then
\begin{equation}\label{input:gcd}
 \sum_v\min_{a=1,2}\log\|S_a\|_v
 =\log\frac{\min_{a=1,2}\|S_a\|_\infty}
                 {\operatorname{lcm}(g_1,g_2)} .
\end{equation}
Indeed, at each prime $\ell$ we have $\|S_a\|_\ell=|g_a|_\ell$.
The smaller of $|g_1|_\ell$ and $|g_2|_\ell$ is the $\ell$-adic
absolute value of $\lcm(g_1,g_2)$.

For example, if $\|S_1\|_\infty\le e^A$ and every entry of
$S_2$ is divisible by $b\ne0$, the sum in~\eqref{input:gcd} is
at most $A-\log|b|$. This is the saving used in condition
\textup{(i)} below. Conditions \textup{(ii)} and \textup{(iii)}
specify the size and precision of the local simulations, and
\textup{(iv)} specifies the polynomial test. The explicit range for $H$ in
\eqref{input:threshold} is justified below.

\begin{proposition}[Single-target obstruction at length two]\label{input:obstruction}
Fix rational numbers $C_*\ge1$, $\rho>0$ and $0<\zeta\le1$.
Choose in order a sufficiently large integer $B$, a sufficiently large
integer $k$, any power of two $Q\ge2$, and a sufficiently large
positive multiple $n$ of $Q^2$. Put $\mathcal X=nB$. For every real
$H$ and integer $T$ satisfying
\begin{equation}\label{input:threshold}
 H\ge\exp(100000\mathcal X),\qquad H\le T\le2H ,
\end{equation}
put $b_{\rm sim}=\lfloor e^{-10\mathcal X}T\rfloor$.
Suppose that the positive integers $f,d_0,r$ satisfy
\[
 f\le Q,\qquad d_0\le r,\qquad \log r\le H,\qquad
 \log(r/d_0)\le n .
\]
The following four conditions are incompatible.
\begin{enumerate}
\item[\textup{(i)}] There is a target $z_*\in\Z^f$ with
$\|z_*\|_\infty\le e^{2H/k}$ and there are two matrices
$S_1,S_2\in\Z^{r\times d_0}$ of rank $d_0$ whose nonzero rows have
disjoint index sets. They satisfy
\begin{equation}\label{input:saving}
 \log\max_{a=1,2}\|S_a\|_\infty\le3TH,\qquad
 \sum_v\min_{a=1,2}\log\|S_a\|_v\le-\zeta TH .
\end{equation}
\item[\textup{(ii)}] An index set $I$ disjoint from $\{*\}$ has
cardinality at most $e^{999\mathcal X}$. Each $i\in I$ has a label
$z_i\in\Z^f$ and a matrix $D_i\in\Z^{r\times d_0}$ such that
\[
 \log^+\|z_i\|_\infty\le e^{-390\mathcal X}H,\qquad
 \log^+\|D_i\|_\infty\le e^{-150\mathcal X}TH .
\]
The labels may repeat, and the $D_i$ may have arbitrary rank.
\item[\textup{(iii)}] For at least $e^{900\mathcal X}$ distinct
primes $\ell$ in the range
\[
 e^{-400\mathcal X}H\le\log\ell\le e^{-399\mathcal X}H
\]
there are pairwise disjoint sets $I_\ell\subseteq I$ for which
\begin{align*}
 z_i&\equiv z_*\pmod{\ell^2}\qquad (i\in I_\ell),\\
 S_1-S_2&\equiv\sum_{i\in I_\ell}D_i\pmod{\ell^{b_{\rm sim}}}.
\end{align*}
\item[\textup{(iv)}] With all the preceding data fixed, there are
arbitrarily large primes $p\equiv1\pmod4$ admitting a
$d_0\times r$ matrix $G$ of scalar polynomials over $\F_p$ on
$W_2^f$, each of weighted degree at most $C_*Tp$, such that
\begin{equation}\label{input:certificate}
 GS_1\equiv I_{d_0}\ \text{at }z_*,
 \qquad GD_i\equiv0\ \text{at }z_i\quad(i\in I).
\end{equation}
Both congruences are on jets through weight $\rho Tp$, with
the integer matrices reduced modulo $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
We follow~\cite[Lemma~5.4]{OAI}, writing $\mathcal X$ for its $X$.
There the sufficient threshold $2^{\mathcal X^2}$ has logarithm
$(\log 2)B^2n^2$. We need a logarithm linear in $n$ for fixed $B$.
The proof first uses $100RB<\mathcal X$ and $H>e^{10000\mathcal X}$,
both valid here. We check the remaining estimates of~\cite[\S5.6]{OAI}
so that the transport construction~\cite[Proposition~4.1]{OAI} and
the comparison across places~\cite[\S5]{OAI} apply unchanged.

The transport matrices move lists of evaluations between scales,
allowing an error of small rank. We use the notation
of~\cite[\S\S4--5]{OAI}. Specializing~\cite[\S\S4.1 and~4.4]{OAI}
gives
\[
 \gamma=\frac{10^{-4}}{4C_*},\quad
 a=\tfrac14\min(1,\rho\gamma),\quad L_0=16,\quad W_0=4,
 \quad C_{\rm dim}=(2L_0/a)^{W_0}.
\]
Set $r_0=1+1/16$, $\lambda=1/(256W_0)$,
$\kappa=10^4L_0/a$ and let $C_{\rm mask}$ be the least
nonnegative integral power of $r_0$ with
$\lambda C_{\rm mask}\ge\kappa+1$.
Take $R=M_{\rm thr}$ as in \cite[Lemma~5.4]{OAI}, increasing it
if necessary to dominate these constants and their reciprocals.
It depends only on $C_*,\rho,\zeta$. Retain
$B>R^{1000}$, $k>2^{B^4}$ and $n>\max(k,100R)$.
The two starting scales $L_-=B/(2W_0)$ and
$L_+=C_{\rm mask}L_-$ satisfy
\[
 B/(2R)\le L_-\le L_+\le RB,\quad
 100RB<\mathcal X,\quad e^{-400\mathcal X}H\ge H^{0.996}.
\]
In the adelic comparison the width is at most $4R$ and the
lower bounds on $B$ are below $R^{15}$ by the functional estimates
in the proof of \cite[Lemma~5.4]{OAI}. Its three scale requirements
$\mathcal X\ge100$, $e^{\mathcal X}\ge\max(4R,\zeta^{-1})$
and $H\ge e^{150\mathcal X}$ hold.

For the interpolation estimates set $q=\lfloor T/(\gamma n)\rfloor$.
Then $H/(2n)\le q\le2RH$ and $\gamma nq\le T\le2\gamma nq$.
The signed sums over the $f$ coordinates incur an additive
logarithmic cost at most $\log n\le\min(H/k,e^{-390\mathcal X}H)$.
Write $\mathcal L(x)=\min\{L_+r_0^j:j\ge0,\ L_+r_0^j\ge x\}$.
Apply $\mathcal L$ to $e^{-388\mathcal X}H,e^{-300\mathcal X}H,10H/k$
to obtain $L_{\rm sk},L_b,L_{\rm end}$, respectively. Since
$x\le\mathcal L(x)\le r_0x$ for $x\ge L_+$, we have
\begin{align*}
 L_{\rm sk}&\le2e^{-388\mathcal X}H\le L_b/2,\\
 e^{-300\mathcal X}H&\le L_b\le2e^{-300\mathcal X}H<10H/k,\qquad
 L_{\rm end}\le10r_0H/k .
\end{align*}
On a path with starting scale $L_*\in\{L_-,L_+\}$ and endpoint
$L_{\rm end}'\le20H$, the square-root term in the interpolation
parameter at scale $L$ satisfies
\[
 e^{-L_*/32}\sqrt{L/L_{\rm end}'}
 \ge e^{-RB/32}/\sqrt{20H}\ge H^{-2/3}.
\]
The repair parameter $e^{-\mathcal X}$ also meets this lower bound.
Consequently each interpolation parameter $\sigma$ satisfies
\[
 H^{-2/3}\le\sigma\le 2e^{-L_-/32}+e^{-\mathcal X}
 \le\min(1/4,a/(2W_0)).
\]
In particular $q\sigma\ge H^{1/3}/(2n)\ge W_0$.
These are the hypotheses for the packet count and interpolation
estimates of \cite[Lemmas~6.2 and~7.3]{ABC}, used in
\cite[\S4.3]{OAI}. The number $m$ of nodes and their
multiplicity $\nu$ satisfy $m\nu\le3L_0q/\sigma\le H^3<\ell$.
On corrected layers $\nu\ge qe^{-\mathcal X}/2$, so
\[
 C_{\rm dim} b_{\rm sim}/\nu
 \le 8Rn e^{-9\mathcal X}\le e^{-8\mathcal X}.
\]
This gives the required error bound for the Taylor corrections
of \cite[Lemma~4.2]{OAI}.

To bound the total rank error along each path, we sum the
contributions over the geometric grid. For $c'\ge1/64$, the terms
$e^{-c'L}$ sum to at most twice their first term, since
$c'(r_0-1)L_*\ge\log 2$. The sum of the square-root factors
$\sqrt{L/L_{\rm end}'}$ is at most $(\sqrt{r_0}-1)^{-1}$.
The ratio $L_{\rm end}/L_{\rm sk}$ is at most $e^{500\mathcal X}$,
so the path that uses the extra term $e^{-\mathcal X}$ has at most
$500R\mathcal X$ steps. The bound for the normalized rank error
on each path in \cite[\S4.4]{OAI}, based on the expansion in
\cite[\S7.4]{ABC}, therefore gives
\[
 R^{10}\big(e^{-L_*/64}+\mathcal X e^{-\mathcal X}\big)
 \le e^{-L_*/128}.
\]
For the changes of shifts at the auxiliary labels, the initial
logarithmic sizes are bounded by $R^3 e^{-388\mathcal X}H$,
since the indices of the nodes are at most $3L_0e^{2\mathcal X}$.
The product and inverse bounds for the triangular masks in
\cite[Lemma~5.4]{OAI} then give a bound
$R^{20}e^{-380\mathcal X}H\le e^{-370\mathcal X}H\le L_b/2$
for the logarithmic sizes of the offsets after conjugation.
Both $L_b$ and $H/k$ exceed $H^{9/10}$. Thus the initial path
has error at most $e^{-\lambda B}$, and the remaining layers
together have error at most
\[
 4e^{-(\kappa+1)B}+R^{20}\mathcal X e^{-\mathcal X}
 \le e^{-\kappa B}.
\]

The length $D$ of the list in \cite[Proposition~4.1]{OAI} satisfies
\[
 \frac{\log D}{H}\le R^{10}
 \left(\frac1k+2e^{-300\mathcal X}+\frac{RB}{H}
            +\frac{(\log H)^2}{H}\right)\le1 .
\]
The last term in parentheses is decreasing in the range in question.
Write $C_2=90L_0(3\cdot2^3\cdot2^2)/(\sqrt{r_0}-1)$ for the
path height constant at length two. The choice of parameters ensures
$C_2 e^{L_+/32}/\gamma\le\min(\sqrt{k},e^{\mathcal X})$.
On corrected layers $m\nu\le3L_0 q e^{\mathcal X}$, and the bound
for the shifts gives joint height at most
$R^5q e^{-369\mathcal X}H$ per layer by \cite[Lemma~4.2]{OAI}.
The target height and joint auxiliary height of the transports,
divided by $TH$, are consequently bounded, respectively, by
\begin{align*}
 &\sqrt{k}\left(20r_0/k+RB/H+4e^{-300\mathcal X}\right)
      \le\zeta/4,\\
 &e^{\mathcal X}\left(RB/H+4e^{-300\mathcal X}\right)
      +R^{20}\mathcal X e^{-369\mathcal X}\le e^{-200\mathcal X}.
\end{align*}
Indeed $k$ is chosen after $B$, and then $n$ can be enlarged
with both of them fixed. These estimates verify the hypotheses of
the transport construction and the tensor comparison used in
\cite[Theorem~3.1]{OAI}. The contradiction there applies with
\eqref{input:threshold}. The final comparison lets $p$ grow after
all integer data have been fixed, so it requires no uniform upper
bound on the first usable certificate prime.
\end{proof}

\begin{remark}\label{input:aspect}
For fixed $B,k,Q$ and $r/d_0\le (2+s)^A$ with $A$ constant,
we may choose $n$ by rounding a sufficiently large constant multiple
of $1+\log(2+s)$ up to a multiple of $Q^2$. In particular,
$\exp(100000\mathcal X)$ then grows at most polynomially in $s$.
The independent requirement $\log r\le H$ still has to be checked.
\end{remark}

\section{A tricanonical model with controlled heights}\label{sec:model}

Let $C$ be the smooth projective normalization of an absolutely
irreducible plane curve of degree $d$ and dense input size $s$. Suppose
that $C$ has genus $g\ge2$. The normalization separates the
branches at singular points and is unchanged over the smooth locus.
Write $K_C$ for the line bundle of regular differentials. Its third
tensor power gives the tricanonical model. Put
\[
 L=K_C^{\otimes3},\qquad D=\deg L=6(g-1),\qquad
 R=\bigoplus_{e\ge0}R_e,\quad R_e=H^0(C,L^e).
\]
Here $L^e=L^{\otimes e}$, and $H^0$ denotes global sections.
The genus formula gives $D\le 3(d-1)(d-2)=O(s)$. We retain $P_s$
from Remark~\ref{not:poly}. For $\alpha$ in a number field $K$
we use the absolute logarithmic Weil height
\[
 h_{\rm W}(\alpha)=
 \frac{1}{[K:\Q]}\sum_v [K_v:\Q_v]\log\max(1,|\alpha|_v),
\]
where $v$ runs over the places of $K$ with absolute values extending
those of $\Q$, and $\Q_v$ denotes the completion below $v$.
This agrees with $h$ on $\Q$ and is independent of $K$.

Two features of the model will be important. Four coordinates suffice
to embed $C$, while the complete section ring provides a basis in which
the cost of repeated multiplication grows linearly with the number of
factors. In a basis of $R_1$, points of the affine cone $\Spec R$
are vectors $Y$ satisfying the homogeneous relations. A section
$a\in R_e$ satisfies $a(\lambda Y)=\lambda^e a(Y)$. We use the
full vector $Y$ for evaluation and only four linear forms in $Y$
for the Witt variables.

\begin{proposition}\label{model:data}
Let $P\in C(\Q)$ lie over a smooth affine point $(\xi,\eta)$ of the
plane model. There is a rational basis of $R_1$, chosen independently
of $P$, with the following properties. Let $Y_*$ be a primitive integral
representative of the image of $P$ in this basis and put
$h=\log\|Y_*\|_\infty$.
\begin{enumerate}
\item Four integral linear combinations $x_0,\ldots,x_3$ of the basis
elements, with coefficients of absolute value at most $P_s$, define
a closed immersion in $\PP^3$. The pencil $[x_0:x_1]$ has no base
point ($x_0,x_1$ never vanish together) and is unramified at $P$.
For a variable point $Y$ of the
affine cone of the complete series put $Y_i=x_i(Y)$ and
$X_i^*=x_i(Y_*)$. Then
\begin{equation}\label{model:height}
 \begin{aligned}
 e^h&\le |X_0^*|\le\max_{0\le i\le3}|X_i^*|\le e^{h+P_s},\\
 \max\{h_{\rm W}(\xi),h_{\rm W}(\eta)\}&\le P_s(1+h).
 \end{aligned}
\end{equation}
\item There are primitive homogeneous integral equations $f_1,f_2$
of degree $D$ and coefficient heights at most $P_s$, vanishing on
the embedded curve, such that
\[
 \Delta=\det\frac{\partial(f_1,f_2)}{\partial(x_2,x_3)},
 \qquad \Delta(X^*)\ne0 .
\]
The equations generate the local ideal along the curve wherever
$\Delta$ is nonzero.
\item Over $S=\Q[x_0,x_1]$, the ring $R$ has a homogeneous free basis
$u_1,\ldots,u_D$ of degrees at most two, with $u_1=1$. There are
derivations $D_0,D_1$ of degree six on $R$ and a section $W\in R_7$
such that $W(Y_*)\ne0$ and
\[
 D_i x_j=W\delta_{ij}\qquad(0\le i,j\le1).
\]
The multiplication table of the $u_\nu$, the expressions for the
original basis of $R_1$, for $W$, and for $D_i u_\nu$ have a common
positive denominator $M_{\rm tab}$. Its logarithm and the logarithms
of the maximum absolute coefficients after clearing denominators
are at most $P_s$.
\end{enumerate}
The choices in \textup{(1)}--\textup{(3)} may depend on $P$, with
all polynomial bounds uniform in $P$.
\end{proposition}

\subsection{Rational bases of pluricanonical forms}

After a shear with integer coefficient in $\{0,\ldots,d\}$ the
coefficient $a$ of $y^d$ is nonzero. Replacing $y$ by $y/a$ and
multiplying the equation by $a^{d-1}$ gives a monic equation
$F(x,y)=0$ in $y$ of total degree $d$. The changes of coordinates and
their inverses have heights at most $P_s$. In $\Q(C)$ put
\[
 \omega=\frac{dx}{F_y},\qquad
 \delta=F_y\partial_x-F_x\partial_y .
\]
Thus $du=(\delta u)\omega$ for each rational function $u$.

\begin{lemma}\label{model:forms}
For $n\ge1$, the space $H^0(C,K_C^{\otimes n})$ has a basis of forms
\[
 \frac{A(x,y)}{F_y(x,y)}\,\omega^{\otimes n},
 \qquad \deg A\le(n+1)d,\qquad \deg_y A<d ,
\]
where the rational coefficients have heights bounded by an absolute
polynomial in $s+n$.
\end{lemma}

\begin{proof}
At a finite geometric point $q$, choose a parameter $z$ with
$x=x(q)+z^b$. The function $y$ is integral over $\Q[x]$. In the
product expressing $F_y$ as a product of differences of roots, the
other $b-1$ conjugates of the branch under $z\mapsto\zeta_b z$
each contribute at least one to the order. Hence
$\operatorname{ord}_q F_y\ge b-1=\operatorname{ord}_q dx$.
At infinity write $x=z^{-b}$. The total degree and monicity imply
$\operatorname{ord}_q y\ge-b$, whence
$\operatorname{ord}_q\omega\le(d-2)b-1$.

If $u\omega^{\otimes n}$ is regular, $u$ is integral at all finite
points and has pole order at most $n(d-2)b$ above infinity. Take
\[
 A(x,T)=\operatorname{Tr}_{\Q(C)/\Q(x)}
 \left(u\,\frac{F(x,T)-F(x,y)}{T-y}\right).
\]
The coefficients are integral at every finite place of $\Q(x)$
over the affine line, so they belong to $\Q[x]$. The coefficient of
$T^j$ has degree at most $n(d-2)+d-1-j$ by the bound at infinity.
If $y_1=y,\ldots,y_d$ are the roots over $\Q(x)$ and $u_i$ the
corresponding conjugates, then
\[
 A(x,T)=\sum_i u_i\prod_{j\ne i}(T-y_j),\qquad
 A(x,y)=uF_y(x,y).
\]
The restriction on $\deg_y A$ makes this representative unique.

The linear conditions on $A$ are precisely
\begin{equation}\label{model:orders}
 \operatorname{ord}_q A\ge
 (n+1)\operatorname{ord}_q F_y-n\operatorname{ord}_q dx .
\end{equation}
It suffices to impose them at infinity and at the finite zeros of $F_y$.
The total order of its poles is at most $d(d-1)$, which also bounds
the total order of its zeros. The finite centers $x(q)$ are roots of
the nonzero resultant $\operatorname{Res}_y(F,F_y)$ and have heights
at most $P_s$ by the determinant and root bounds.

Let $r_q$ denote the right side of~\eqref{model:orders}. The
finite branches contribute at most $(n+1)d(d-1)$ conditions in
total. At infinity $z^{b(n+1)d}A$ is regular, so the number of
coefficients to test at that branch is
\[
 \max\{0,r_q+b(n+1)d\}=O((n+1)d^2).
\]
Indeed $\operatorname{ord}_q dx=-b-1$, $b\le d$, and the total
zero order of $F_y$ is at most $d(d-1)$. There are at most $d$
branches at infinity and at most $d((n+1)d+1)$ unknowns. At finite points
use the equation $F(x(q)+z^b,y)=0$. At infinity use
$z^{bd}F(z^{-b},z^{-b}Y)=0$ with $Y=z^b y$. These equations are
monic and separable in the dependent variable and their degrees and
logarithmic heights are bounded by $P_s$. The quantitative Eisenstein
theorem of Bilu and Borichev~\cite[Theorem~6.1]{BB} gives
$h_{\rm W}(a_j)\le (1+j)P_s$ for the coefficients of each resulting
series $\sum_{j\ge0}a_jz^j$. Thus all required heights are polynomial
in $s+n$. The same holds
for the entries of the linear system, by expanding the monomials of
$A$ and applying the local triangle inequalities.

The simultaneous kernel is Galois invariant, since all geometric
branches occur. The unique reduced row echelon matrix of the row
space therefore has rational entries. Its nonzero entries are ratios
of minors. For any $r\times r$ submatrix $B$ the determinant expansion
at each place gives
\[
 h_{\rm W}(\det B)\le\log(r!)+\sum_{i,j}h_{\rm W}(B_{ij}).
\]
The factor $r!$ is needed only at the infinite places. Thus the
degree of the compositum of the coefficient fields does not enter
the estimate. Solving for the pivot variables proves
the lemma.
\end{proof}

Use the lemma with $n=3$ for the fixed basis of $R_1$. Products and
linear relations among the displayed forms can be computed by clearing
common denominators and reducing in $y$ modulo $F$. For a polynomial
number of factors of polynomial degree and coefficient height the
resulting logarithmic heights are still polynomial in $s$. Indeed, a
single reduction of the highest power of $y$ increases the coefficient
one-norm by a factor of at most $1+\|F\|_1$. We will apply this
observation to construct finitely many tables. Higher powers in the
argument below will be estimated by iterating those tables.

\subsection{Projection and local equations}

For an effective divisor $E$ of degree two, Serre duality gives
$H^1(C,L(-E))=0$ since $\deg(K_C\otimes L^{-1}(E))=2g-D<0$.
Thus sections of $L$ can prescribe two values, or a value and a
first derivative at the same point. We use this separation property
in each projection below. Choose the coefficients of $x_0$ to be the signs
of the corresponding coordinates of $Y_*$, choosing either sign at
zero. This gives the first inequality of~\eqref{model:height}.
Choose $x_1$ nonvanishing at every zero of $x_0$ with
$dt(P)\ne0$ for $t=x_1/x_0$. Each condition excludes a proper
hyperplane. A union of $r$ proper hyperplanes can be avoided on
$\{0,\ldots,r\}^{\dim R_1}$ by applying polynomial interpolation to
the product of their defining equations. This applies also to
hyperplanes defined over $\overline{\Q}$. The resulting map $t$ has
degree $D$.

Choose $x_2/x_0$ separating the distinct points of $t^{-1}(t(P))$.
The projection $[x_0:x_1:x_2]$ has a single point over the image of
$P$ and is unramified there. Upon factoring through the normalization
of the plane image, the sum of the ramification indices over the
corresponding point is one. Thus the projection is birational, the
image has degree $D$, and it is smooth at the image of $P$ since
there is one branch with local parameter $t-t(P)$.

Over an algebraic closure let $\nu:C\to C'$ denote the plane
normalization. At a singular point $Q$, the delta invariant
$\delta_Q=\dim(\nu_*\cO_C/\cO_{C'})_Q$ measures the failure of
regular functions on the branches to descend. The genus formula
and the independent constants on the branches give
\[
 \sum_Q\delta_Q=\tfrac12(D-1)(D-2)-g,\qquad
 \#\nu^{-1}(Q)\le1+\delta_Q .
\]
Choose $x_3$ to separate the
branches at each singularity and to have nonzero differential in a
local affine chart wherever the preceding projection has zero
differential. Here we divide by whichever of $x_0,x_1$ is nonzero.
Also require $x_3/x_0$ to separate the distinct points over $t(P)$.
These choices exclude only polynomially many hyperplanes, all proper
by very ampleness. We can also ensure linear independence at each
step. The four sections separate points and tangent directions and
hence define a closed immersion.

Let $f_1,f_2$ define the plane images obtained with $x_2,x_3$,
respectively. For each image the homogeneous relation of degree $D$
is unique up to scale. Substitution of the degree-$D$ monomials
in three variables followed by the preceding reduction and a minors
bound gives primitive integral equations of coefficient heights
at most $P_s$. In both plane images $t$ is a local parameter at the
image of $P$, so the two partial derivatives in the respective last
coordinates are nonzero there. This proves the assertion on $\Delta$.
Where this determinant is nonzero the two equations define a smooth
local complete intersection of the same dimension as the embedded
curve, and hence generate its ideal locally.

\subsection{Multiplication and differentiation}

The base point free pencil gives the exact sequence
\[
 0\longrightarrow L^{e-2}\longrightarrow (L^{e-1})^{\oplus2}
 \xrightarrow{(x_0,x_1)} L^e\longrightarrow0 .
\]
For $e\ge3$, $\deg L^{e-2}>2g-2$, so $H^1(C,L^{e-2})=0$.
Thus $R_e=x_0R_{e-1}+x_1R_{e-1}$ in these degrees. Choose homogeneous lifts
$u_\nu$ of bases of $R_e/(x_0,x_1)R_{e-1}$ in degrees $0,1,2$,
starting with $u_1=1$. In degree one take a subset of the original
basis. In degree two take products of elements of this basis, using
normal generation~\cite{GL}, namely the surjectivity of
$\Sym^e R_1\to R_e$ for $D\ge2g+1$.
In particular all $u_\nu(Y_*)$ are integers. These lifts
generate $R$ over $S$. By Riemann--Roch~\cite[Tag~0B5B]{Stacks}, the Hilbert series
of $R$ is
\[
 \sum_{e\ge0}(\dim R_e)z^e
 =1+\sum_{e\ge1}(eD+1-g)z^e
 =\frac{1+(D-g-1)z+gz^2}{(1-z)^2}.
\]
The dimensions of the three quotients are $1,D-g-1,g$, respectively,
by the pencil sequence. Thus the surjection from the free module on
these lifts is an isomorphism in each degree. We call
$x_0^i x_1^j u_\nu$ with $i+j+\deg u_\nu=e$ the standard basis of
$R_e$. In particular
\begin{equation}\label{model:dimension}
 \dim_{\Q} R_{\le a}
 =1+\tfrac12 Da(a+1)+(1-g)a\le 1+D(a+1)^2,\quad
 R_{\le a}=\bigoplus_{e=0}^a R_e .
\end{equation}

Put $w=x_0\,dx_1-x_1\,dx_0$ in a local frame of $L$. The terms
involving the differential of the frame cancel, giving a global
section of $L^2\otimes K_C$. Its cube $W=w^3$ lies in $R_7$ and
$W(Y_*)\ne0$. For $a\in R_e$, let $v=a/x_0^e$ on $x_0\ne0$ and put
\[
 D_1a=W x_0^{e-1}\frac{dv}{dt},\qquad
 D_0a=W x_0^{e-1}\left(ev-t\frac{dv}{dt}\right).
\]
In this chart $w=x_0^2dt$, so $W$ cancels the poles at ramification
points. On the other chart the corresponding formulas use $1/t$,
exchange $x_0,x_1$ and $D_0,D_1$, and retain the same section $W$.
The chain rule gives agreement on the overlap. These maps are
derivations with values in degree $e+6$, and $D_i x_j=W\delta_{ij}$
for $0\le i,j\le1$.

To construct the multiplication table it suffices to expand
$u_\nu u_\mu$ in degrees at most four. For $W$ and $D_i u_\nu$ the
identity $du=(\delta u)\omega$ reduces the computations to rational
function arithmetic in bounded tensor powers of $K_C$. Clearing
denominators and solving the resulting linear equations in the
standard bases gives the required height bounds. There are only
polynomially many entries, so their denominators admit a common
multiple $M_{\rm tab}$ with $\log M_{\rm tab}\le P_s$.

\subsection{Heights on the plane model}

Write $t=B(x,y)/A(x,y)$ using Lemma~\ref{model:forms} and the chosen
linear combinations. The resultant of $F$ and $A(x,y)T-B(x,y)$
with respect to $y$ is nonzero, since $A$ is nonzero in the function
field. Its degree and logarithmic height are bounded by $P_s$. The
primitive irreducible equation $G(x,T)$ of the image of $(x,t)$
divides this resultant. For a resultant of total degree $b$, the
Kronecker substitution $(x,T)=(z,z^{b+1})$ preserves the coefficients
of both polynomials and gives degree at most $b(b+1)$. The univariate
factor bound of Section~\ref{sec:low} thus applies to $G$. Since $t$ is
nonconstant, $\deg_xG>0$ and $G(x,t(P))$ cannot vanish identically
as a polynomial in $x$, for otherwise $T-t(P)$ would divide $G$.
The identity $G(x,t)=0$ holds at $P$ even if a chosen expression for
$t$ has a removable singularity there. The root bound yields
\[
 h_{\rm W}(x(P))\le P_s(1+h_{\rm W}(t(P)))\le P_s(1+h).
\]
The monic equation gives this bound for $y(P)$ as well. Inverting
the initial coordinate changes proves~\eqref{model:height} and
completes the proof of Proposition~\ref{model:data}.

\subsection{Two integral consequences}

Each original degree-one basis element acts on the free $S$-module
$R$ by multiplication. Its characteristic polynomial is monic and
the coefficient indexed by $i$ is homogeneous of degree $i$ in
$x_0,x_1$, by the grading. There is a common positive integer $N$
of logarithm at most $P_s$ clearing all these coefficients, by the
table bounds and the determinant expansion. At any prime dividing
both $X_0^*,X_1^*$ choose a coordinate of $Y_*$ which is a unit there.
Writing $y_*$ for this coordinate and $G_*=\gcd(X_0^*,X_1^*)$,
the characteristic equation gives
\[
 Ny_*^D=-\sum_{i=1}^D (N c_i)(X_0^*,X_1^*)y_*^{D-i}
       \equiv0\pmod{G_*},
\]
where $c_i$ has degree $i$. Taking valuations prime by prime gives
$G_*\mid N$. For any fixed positive integer $m$,
the Euclidean algorithm therefore supplies integers $b_0^*,b_1^*,c$
with $c>0$ and
\begin{equation}\label{model:bezout}
 \begin{aligned}
 b_0^*(X_0^*)^m+b_1^*(X_1^*)^m&=c,\qquad \log c\le P_s,\\
 \log\max(1,|b_0^*|,|b_1^*|)&\le mh+P_s .
 \end{aligned}
\end{equation}

For $j\ge0$ define the order-$j$ Taylor map at the cone point by
\begin{equation}\label{model:jets}
 \mathcal T_j(a)=
 \sum_{r+t\le j}
 \frac{(D_0^rD_1^t a)(Y_*)}{r!\,t!}\,v_0^r v_1^t
 \ \in\ \Q[v_0,v_1]/(v_0,v_1)^{j+1}.
\end{equation}
This map gives a truncated Taylor expansion in two cone directions.
It is multiplicative since it applies $\exp(v_0D_0)\exp(v_1D_1)$
in that order, then evaluates and truncates. The derivations need
not commute. The linear parts of the images of
$x_i-X_i^*$ are $W(Y_*)v_i$ for $i=0,1$. Successive lifting in the
degree filtration now shows that polynomials of degree at most $j$
in $x_0,x_1$ map onto the whole target.

\begin{lemma}\label{model:jetbound}
For every standard basis element of $R_e$, the coefficients
of~\eqref{model:jets} have common denominator dividing
$j!M_{\rm tab}^{O(j)}$ and logarithmic absolute values bounded above by
\begin{equation}\label{model:jetcost}
 (e+6j)h+(e+j)P_s+O\big(j\log(e+6j+2)\big).
\end{equation}
A product of $r$ standard basis elements expands in the standard basis
with common denominator dividing $M_{\rm tab}^r$ and logarithmic
coefficient one-norm at most $rP_s$.
\end{lemma}

\begin{proof}
Each additional factor requires a single table substitution for the
product of two $u_\nu$. This proves the multiplication estimate by
submultiplicativity of the coefficient one-norm. Applying $D_i$ in
degree $e$ requires a bounded number of such substitutions and
integer multipliers of size at most $e+1$.
Writing $\|a\|_1$ for the sum of the absolute values of the
standard basis coefficients in degree $e$, we obtain
\[
 \|D_i a\|_1\le (e+1)\exp(P_s)\|a\|_1,\qquad
 \|D_0^rD_1^t a\|_1\le\bigl((e+6j+1)\exp(P_s)\bigr)^j\|a\|_1
\]
for $r+t\le j$. Each step contributes a bounded power of
$M_{\rm tab}$ to the denominator, and $r!t!\mid j!$. Every standard basis element
in degree $e'$ has integral value of absolute value at most
$\exp(e'(h+P_s))$ at $Y_*$. This gives~\eqref{model:jetcost}.
\end{proof}

All the data can be spread out over a localization of $\Z$ away
from finitely many primes. In particular smoothness, the closed
immersion, the pencil and the nonvanishing conditions at $P$ persist
there. The standard bases remain bases in all degrees by the pencil
sequence and the same Hilbert series, after ensuring the required
ranks in degrees at most two. For fixed $j$, the assertion about
the image of~\eqref{model:jets} persists at all sufficiently large
primes, by excluding primes dividing the denominators, $j!$ or
$W(Y_*)$.

\section{Witt forms on a thickened curve}\label{sec:bundle}

OpenAI's transfer theorem for Witt sections
\cite[Theorem~12.1]{OAI} assumes that the variety is birational
to projective space. The proof uses a rational chart to retract
onto a multicone and to test orders of vanishing
\cite[Appendix~B]{OAI}. A curve of genus at least two admits no
such chart. Here we construct a section nonzero at a prescribed
lift and extend its representatives to the Frobenius inverse image.
Section~\ref{sec:local} then controls the denominators in the
resulting local identity.

Fix the data of Proposition~\ref{model:data}, including a smooth
rational point of the original affine curve and its lift $P$.
In the rest of the high-genus argument set $m=100$.
We write $Y$ for a variable point of the affine cone $\Spec R$,
$Y_i=x_i(Y)$ for the four projected coordinates and
$X_i^*=x_i(Y_*)$ for their values at the chosen integral lift.
In particular $X_0^*\ne0$.

We now reduce modulo a sufficiently large prime $p$ as at the end
of Section~\ref{sec:model}. The same model over a localization of
$\Z$ gives a flat lift of the embedded curve modulo $p^2$. We keep
the notation for its reduction modulo $p$ and write $R_p$ for the
reduced section ring. The excluded primes may depend on the point.

We seek two representatives $A_0,A_1$ of multiples of one section.
This will give $Y_1^m A_0=Y_0^m A_1$ modulo the local relations
of Section~\ref{sec:local}, with $A_0$ nonzero at the chosen lift.

\subsection{The bundle of linear forms}
Let $\cI$ be the ideal sheaf of $C\subset\PP^3_{\F_p}$ and let
$\cN$ be its normal bundle. Set
\[
 l=\floor{p/200},\qquad q=\floor{p/20},\qquad
 C_j=V(\cI^j)\quad(j\ge1).
\]
The absolute Frobenius on the ambient space induces a map
$\phi:C_l\to C$, since $\cI^{[p]}\subset\cI^l$. Here $\cI^{[p]}$
is the ideal locally generated by $p$th powers of sections of
$\cI$. To see the difference between the two ideals, take local
normal parameters $r_1,r_2$ cutting out $C$. Then
\[
 \cI^j=(r_1^a r_2^{j-a}:0\le a\le j),\qquad
 \cI^{[p]}=(r_1^p,r_2^p).
\]
Thus the thickening $C_j$ retains terms of total normal degree
less than $j$. The map $\phi$ raises coordinates to their $p$th
powers. We write $\cO(a)$ for the restricted ambient twist, so
$\cO_C(a)=L^a$ and $\deg\cO_C(a)=aD$.

Write $(U_i,V_i)_{0\le i\le3}$ for four Witt vectors, with weights
$1,p$. For an integral homogeneous equation $f$ of the lifted
curve, the second component of its evaluation is
\begin{equation}\label{eq:witt-form}
 \begin{split}
 f^{[1]}(U,V)&=c_f(U)+\sum_{i=0}^3
          (\partial_i f)(U)^p V_i,\\
 c_f(U)&=\frac{f(U^p)-f(U)^p}{p}\pmod p .
 \end{split}
\end{equation}
The quotient is formed over the integers before reduction.
For a lift only defined modulo $p^2$, the same formula is
independent of the choice of integral representatives.
We regard $a+\sum b_iV_i$ as its coefficient vector $(a,b_0,\ldots,b_3)$.
In weight $t$ its entries have degrees $t,t-p,\ldots,t-p$ in $U$.
The following quotient identifies forms that differ by equations
of the lifted curve.

\begin{lemma}\label{lem:bundle}
On $C_l$ the coefficient vectors of~\eqref{eq:witt-form} define
an exact sequence of vector bundles
\begin{equation}\label{eq:normal-seq}
 0\longrightarrow\phi^*\cN^\vee
 \longrightarrow\cO\oplus\cO(-p)^{\oplus4}
 \longrightarrow\cE\longrightarrow0.
\end{equation}
Pairing with $(0,U_0^p,\ldots,U_3^p)$ induces a surjection
$\cE\to\cO$. Its kernel $\cE'$ has rank two and restricts to
an extension
\begin{equation}\label{eq:extension}
 0\longrightarrow\cO_C\longrightarrow\cE'|_C
 \longrightarrow F_C^*K_C\longrightarrow0 ,
\end{equation}
where $F_C$ is the absolute Frobenius of $C$.
\end{lemma}

\begin{proof}
Work locally with lifts in the ideal of the flat model modulo $p^2$.
Two lifts of the same equation differ by $p$ times a function whose
reduction vanishes on $C$, by flatness. Its contribution to the
second coordinate lies in $\cI^p$. The correction for adding two
equations also belongs to $\cI^p$, since every monomial of the
correction has total degree $p$ in their first components. For
a local multiplier $a$ the product formula gives
\[
             (af)^{[1]}=a(U)^p f^{[1]}\pmod{\cI^p}.
\]
In particular products of two equations give zero. These rules
mean that $f\mapsto f^{[1]}$ factors through the conormal
bundle $\cN^\vee=\cI/\cI^2$, which records equations to first
order in the normal directions. The factor $a(U)^p$ accounts for
the pullback by $\phi$ in~\eqref{eq:normal-seq}.
In homogeneous coordinates the equality
of weights in~\eqref{eq:witt-form} gives the displayed twists.
Some two-by-two minor of the gradients of local equations is a unit
at each point, and its $p$th power remains a unit on $C_l$.
This proves the subbundle assertion.

Euler's identity gives
$\sum U_i^p(\partial_i f)(U)^p=(\deg f)^p f(U)^p=0$
on $C_l$. The radial pairing therefore descends to the quotient
and is surjective. On $C$, the Frobenius pullbacks of the Euler and conormal
sequences give
\[
 \begin{aligned}
 \ker\bigl(\cO_C(-p)^{\oplus4}\xrightarrow{(U_i^p)}\cO_C\bigr)
      &= F_C^*(\Omega^1_{\PP^3}|_C),\\
 F_C^*(\Omega^1_{\PP^3}|_C)/F_C^*\cN^\vee&=F_C^*K_C .
 \end{aligned}
\]
The gradient map is injective on fibers, so the image of the
constant summand is a line subbundle of $\cE'|_C$. The second
identity identifies the quotient, proving~\eqref{eq:extension}.
\end{proof}

\subsection{A lower slope bound}

For a nonzero vector bundle $B$ on $C$ write
\[
 \mu(B)=\frac{\deg(\det B)}{\operatorname{rank} B},\qquad
 \mu_{\min}(B)=\min_{B\twoheadrightarrow Q\ne0}\mu(Q)
\]
over quotient bundles. We need a lower bound because Serre duality
gives $H^1(C,B)^\vee=\operatorname{Hom}(B,K_C)$. A nonzero map
would have image a line bundle of degree at most $2g-2$, so
$\mu_{\min}(B)>2g-2$ implies $H^1(C,B)=0$.

\begin{lemma}\label{lem:slope}
The least slope of a nonzero quotient bundle of $\cE'|_C$, taken
over an algebraic closure, is at least $(p-1)(g-1)$.
\end{lemma}

\begin{proof}
Frobenius multiplies degrees by $p$, so~\eqref{eq:extension}
gives $\mu(\cE'|_C)=p(g-1)$. A line quotient dualizes to a line
subbundle $M\subset(\cE'|_C)^\vee$ with locally free quotient.
We must show $\deg M\le-(p-1)(g-1)$. If the projection to $\cO_C$ in the
dual of~\eqref{eq:extension} is zero, $M$ is contained in
$F_C^*T_C$, of degree $-p(2g-2)$. Otherwise let $E$ be the zero
divisor of the projection. Thus $\deg M=-\deg E$.

Normalize the meromorphic generator of $M$ to have constant
coordinate $1$. On the chart $U_r=1$, with $u_i=U_i/U_r$,
there is a unique representative modulo the radial vector with
$w_r=0$. Its remaining coordinates $w_i$ have poles bounded by
$E$. For each dehomogenized equation they satisfy
\begin{equation}\label{eq:local-lift}
              c_f(u)+\sum_{i\ne r}(\partial_i f)(u)^p w_i=0 .
\end{equation}
We claim that the rule
\[
          F_C^*du_i\longmapsto u_i^{p-1}du_i+dw_i
\]
defines a nonzero homomorphism
$F_C^*K_C\to K_C(E+E_{\rm red})$.
Here $E_{\rm red}$ counts each pole once. The pullbacks
$F_C^*du_i$ for $i\ne r$ together generate $F_C^*K_C$ on this chart,
although $d(u_i^p)=0$.
Differentiating the integral expression for $c_f$ before reduction
gives on $C$
\[
       dc_f=\sum_{i\ne r}(\partial_i f)(u)^p u_i^{p-1}du_i .
\]
The term involving $f^{p-1}df$ vanishes. Differentiation
of~\eqref{eq:local-lift} proves compatibility with the relations.
On changing the denominator to $u_j$, the new representative has
\[
       w'_i=u_j^{-p}w_i-u_i^p u_j^{-2p}w_j .
\]
Substitution verifies the transition rule for the pulled-back
differentials. Each differentiation raises a pole order by at
most one. Finally choose a point and a local parameter
$t=u_i-a$ there, possible because the curve is embedded smoothly.
The coefficient of $t^{p-1}dt$ in $(t+a)^{p-1}dt$ is $1$,
whereas it is zero in the differential of every Laurent series in
characteristic $p$. Hence the map is nonzero.

Comparison of degrees now gives
\[
       2\deg E\ \ge\ \deg(E+E_{\rm red})
          \ \ge\ (p-1)(2g-2).
\]
This bounds $\deg M$ as required.
\end{proof}

\subsection{Two representatives of one section}
The integer point $X^*$ gives a Witt lift in the affine cone.
By~\eqref{eq:witt-form}, evaluation at this lift kills the
conormal relations. Its restriction to the kernel $\cE'$ of the radial pairing
is nonzero, since it takes value one on the class of the constant vector.
The chosen nonzero cone representative also trivializes the twists
at the point.

\begin{proposition}\label{prop:representatives}
There exists $\sigma\in H^0(C_l,\cE'(-q))$ whose value on this
lift is nonzero. For $i=0,1$, the section $U_i^{mp}\sigma$ admits
a representative of the form
\begin{equation}\label{eq:A}
 \begin{split}
 A_i&=\sum_{a,e} U^a V^e s_{i,a,e}(Y),\qquad
       s_{i,a,e}\in (R_p)_{j(a,e)},\\
 |a|+p|e|+p j(a,e)&=mp-q,\qquad
 0\le a_\nu<p,\quad |e|\le1,\quad j(a,e)\ge0 .
 \end{split}
\end{equation}
The representation is interpreted on $C_l$ with $U_\nu^p=Y_\nu$.
In particular $A_0$ is nonzero at the target.
\end{proposition}

\begin{proof}
The normal bundle is globally generated as a quotient of the
restricted tangent bundle of projective space. The tangent sequence
gives $\deg\cN=4D-\deg T_C=26(g-1)$. Saturating a nonzero section gives a filtration
with two line bundle factors of degrees between $0$ and $26(g-1)$.
Consequently $\Sym^j\cN^\vee$ has a filtration by line bundles of
degrees at least $-26j(g-1)$.

Each step of the thickening adds one homogeneous degree in the
normal parameters. Since the embedding is regular~\cite[Tag~063M]{Stacks},
\[
 \ker(\cO_{C_{j+1}}\to\cO_{C_j})
 =\cI^j/\cI^{j+1}\simeq\Sym^j\cN^\vee .
\]
For $B=\cE'|_C(-q)$, it suffices that $H^1(C,B(-P))=0$ to
prescribe a value at $P$ and that $H^1(C,B\otimes\Sym^j\cN^\vee)=0$
to lift from $C_j$ to $C_{j+1}$. By Lemma~\ref{lem:slope},
the least slopes of the corresponding filtration factors are
bounded below, even allowing the twist by $-P$, by
\begin{equation}\label{eq:slope-room}
 (p-1-6q-26j)(g-1)-1
 \ge (0.57p-1)(g-1)-1>2g-2
\end{equation}
for $0\le j<l$ and large $p$. Thus we can choose a value pairing
nontrivially with the Witt lift and extend it through all layers.
This gives $\sigma$.

Multiply by $U_i^{mp}$ and use~\eqref{eq:normal-seq} twisted
by $mp-q$. The obstruction to lifting the section is in
$H^1(C_l,\phi^*\cN^\vee(mp-q))$. On the $j$th layer the lower
degree bound for its line bundle factors is
\[
        \bigl(6(mp-q)-26p-26j\bigr)(g-1)>2g-2 .
\]
Thus we obtain coefficients in $\cO(mp-q)$ and
$\cO(mp-q-p)$ on $C_l$.

We explain why these coefficients give~\eqref{eq:A} even when the
restriction $H^0(\PP^3,\cO(t))\to H^0(C,L^t)$ need not be
surjective for the chosen projection. Put
$C_{[p]}=V(\cI^{[p]})$. The coefficients extend from $C_l$ to
$C_{[p]}$. In fact the kernel of restriction has layers which are
quotients of $\Sym^j\cN^\vee$ for $l\le j\le2(p-1)$, before
twisting. In two local normal parameters both exponents are
less than $p$ on the Frobenius inverse image. For either twist
$t\ge mp-q-p$ the lower degree bound
$(6t-26j)(g-1)>2g-2$ gives $H^1=0$ on the symmetric powers
and hence on their quotients, since $H^2$ on the curve vanishes.

For the ambient Frobenius $F_{\PP^3}$, the graded monomial
decomposition gives
\[
 F_{\PP^3*}\cO_{\PP^3}(t)=
 \bigoplus_{\substack{0\le a_\nu<p\\ |a|\equiv t\pmod p}}
              U^a\cO_{\PP^3}\bigl((t-|a|)/p\bigr).
\]
Indeed separate the exponent of each variable into a multiple
of $p$ and a remainder and sheafify. Finite base change to $C$
identifies the restriction of the left side with the pushforward
of $\cO_{C_{[p]}}(t)$. Taking sections for the two twists yields
\eqref{eq:A}. Finally $X_0^*\ne0$ remains nonzero for all the
primes under consideration.
\end{proof}

\section{Local equations and the degree of the error}\label{sec:local}

We next control ideal membership with bounds that remain linear in
the certificate prime $p$. Write
\[
   \Lambda=Y_0\Delta(Y),\qquad
   \Delta(U)=\det\frac{\partial(f_1,f_2)}{\partial(U_2,U_3)} .
\]
In $\Delta(Y)$ the four variables are replaced by their projected
coordinates. By construction $\Lambda(Y_*)\ne0$. In a localization
of the graded ring we record a coefficient as $a/\Lambda^b$ and
bound $\deg_R a$ and $b$ separately. Each factor $U_i^p$ becomes
just one factor $Y_i$ in the section ring.
We will allow degree $P_s p$ in $U$ while keeping both $\deg_R a$
and $b$ independent of $p$.

\begin{lemma}\label{lem:membership}
In $R_p[1/\Lambda][U,V]$ one has
\begin{equation}\label{eq:membership}
 \begin{split}
 Y_1^m A_0-Y_0^m A_1\ \in\ \big(&U_i^p-Y_i\ (0\le i\le3),\
     f_1^{[1]},f_2^{[1]},\\
   & f_1(U)^a f_2(U)^{l-a}\ (0\le a\le l)\big).
 \end{split}
\end{equation}
There is a representation in which each product has $V$-degree
at most one, $U$-degree at most $P_s p$, and numerator degree in
$R_p$ and exponent of $\Lambda$ in the denominator at most $P_s$.
\end{lemma}

\begin{proof}
After inverting $Y_0$, the homogeneous coordinate ring of the
projected image and the full section ring agree. Their degree-zero
parts after localization are both the affine coordinate ring of
the complement of $(x_0=0)$ on $C$, and $x_0$ is now an invertible
element of degree one. Hence on this open cone the coordinate ring
of the Frobenius inverse image localized further at $\Delta(Y)$ is
\[
 \mathcal A=R_p[1/\Lambda][U]/
                  (U_i^p-Y_i:0\le i\le3).
\]
Quotienting by $(f_1(U),f_2(U))^l$ gives the corresponding cone
over $C_l$, since the two equations generate the ideal locally
on this open set and $\cI^{[p]}\subset\cI^l$.
Proposition~\ref{prop:representatives} identifies the two products
in~\eqref{eq:membership} in the quotient bundle there.

To eliminate $V_2,V_3$, write the difference in~\eqref{eq:membership}
as $B+\sum_i B_iV_i$.
In $\mathcal A$ the coefficients of $V_2,V_3$ in the two equations
form the matrix
\[
 H=\bigl((\partial_i f_j)(Y)\bigr)_{j=1,2;\,i=2,3},\qquad
 (\lambda_1,\lambda_2)=(B_2,B_3)\frac{\operatorname{adj}H}{\Delta(Y)} .
\]
Here $(\partial_i f_j)(U)^p=(\partial_i f_j)(Y)$ and $\det H=\Delta(Y)$.
Subtracting $\lambda_1 f_1^{[1]}+\lambda_2 f_2^{[1]}$ leaves only
the coefficients of $1,V_0,V_1$. Each belongs to $(f_1,f_2)^l$
by the bundle identity, since the two eliminated coefficients
determine the combination uniquely.

To divide these coefficients by the generators of $(f_1,f_2)^l$
with controlled degrees, use the coordinates
$t=(U_0,U_1,f_1(U),f_2(U))$. The $t^\alpha$ with
$0\le\alpha_i<p$ form a basis of $\mathcal A$ over $R_p[1/\Lambda]$.
Indeed, writing $U_i=y_i+\eta_i$ with $y_i^p=Y_i$ gives the fiber
\[
 \overline{\F}_p[\eta_0,\ldots,\eta_3]/(\eta_0^p,\ldots,\eta_3^p)
\]
at a geometric closed point. The linear part of $t(U)-t(y)$ has
determinant $\Delta(y)\ne0$. Filtration
by the maximal ideal gives the assertion in the fiber, hence over
the base. Since $t_2^p=t_3^p=0$, membership in $(f_1,f_2)^l$ means
that only terms with $\alpha_2+\alpha_3\ge l$ occur.

Let $\cL_U$ extract the coefficient of $\prod_i U_i^{p-1}$ in
the original basis. To avoid inverting a matrix of size $p^4$,
we compute the dual basis by extracting this single coefficient.
For $0\le\beta_i<p$ we have
\begin{equation}\label{eq:top-form}
 \cL_U\bigl(\Delta(U)t^\beta\bigr)=
 \begin{cases}
   \Delta(Y),&\beta_i=p-1\ \text{for all }i,\\
   0,&\text{otherwise}.
 \end{cases}
\end{equation}
The relative differentials are free on the $dU_i$ because
$d(U_i^p-Y_i)=0$ over the base. If $\beta_i<p-1$, the form $t^\beta\,dt_0\wedge\cdots\wedge dt_3$
is exact. A primitive is
\[
 \frac{(-1)^i t^{\beta+\mathbf e_i}}{\beta_i+1}\,
 dt_0\wedge\cdots\wedge\widehat{dt_i}\wedge\cdots\wedge dt_3 ,
\]
where the hat omits a factor. In $U$-coordinates the coefficient
of an exact top form is a sum of partial derivatives, each killed
by $\cL_U$. In the remaining case work
in a geometric fiber, translate to its origin and use the vanishing
just proved to drop all lower terms of the translated product.
Only the linear part contributes in top degree. On the top
component of the truncated polynomial algebra a linear substitution
acts by the $(p-1)$st power of its determinant, as one checks on
elementary and diagonal matrices. The Jacobian contributes one
more factor, giving $\Delta(U)^p=\Delta(Y)$. The base is reduced,
so the equality holds in the ring.

For $E\in\mathcal A$ the coefficient of $t^\alpha$ is therefore
\[
   \Delta(Y)^{-1}\cL_U\!\left(
          \Delta(U)t^{(p-1)\mathbf1-\alpha}E\right).
\]
Here an exponent at least $p$ is reduced using $t_i^p$ in the
base ring and cannot contribute the top term, since it is at most
$2p-2$. We now track the degrees in this formula. The coefficient $E$
after elimination has $\deg_U E\le P_s p$, since
$\deg_U c_{f_j}\le Dp$ and~\eqref{eq:A} has $|a|\le4(p-1)$.
Consequently
\[
 \deg_U\bigl(\Delta(U)t^{(p-1)\mathbf1-\alpha}E\bigr)
 \le 2(D-1)+(2+2D)(p-1)+\deg_U E\le P_s p .
\]
A monomial $U^\nu$ reduces to $Y^\gamma U^{\nu-p\gamma}$ with
$\gamma_i=\floor{\nu_i/p}$ and $|\gamma|\le|\nu|/p\le P_s$.
The elimination and the coefficient extraction each introduce at
most one inverse $\Delta(Y)^{-1}=Y_0/\Lambda$. For a surviving
$t^\alpha$ take $a=\min(\alpha_2,l)$ and factor out
$f_1^a f_2^{l-a}$. Finally undo the reductions by monic division
by $U_i^p-Y_i$. Each replacement lowers the $U$-degree by $p$
and adds one to the section degree.
These operations preserve the stated bounds.
\end{proof}

\section{Auxiliary labels and product jets}\label{sec:labels}

To prove Theorem~\ref{thm:height} by contradiction, we construct
data satisfying all four conditions of Proposition~\ref{input:obstruction}
from a sequence violating~\eqref{eq:height}.

At a singular point $F$ and a nonzero partial derivative $F'$
both vanish. They are coprime by absolute irreducibility. For
$R_X=\operatorname{Res}_Y(F,F')\ne0$ the Sylvester determinant gives
\[
 \deg R_X\le 2d^2,\qquad
 \log\|R_X\|_\infty=O\bigl(d(s+\log(d+1))\bigr),
\]
where the norm is the largest absolute coefficient. The rational
root bound in each coordinate gives height at most $P_s$.

If Theorem~\ref{thm:height} fails, \eqref{model:height} thus gives
a sequence of smooth points for which $h$ exceeds every fixed
polynomial in $s$ eventually. Equivalently, one can choose the
$i$th point with $h>(2+s)^i$. All statements below concern
sufficiently late terms of this sequence. The labels and integer
matrices will be fixed for each such term. We describe polynomial
identities valid at every sufficiently large good prime $p$ to
determine which rows the matrices must contain.

\subsection{Parameters and integer labels}
In Proposition~\ref{input:obstruction} take
\begin{equation}\label{eq:parameters}
 \rho=10^{-12},\qquad C_*=10,\qquad\zeta=10^{-6}.
\end{equation}
Choose the absolute constants $B,k$ in the indicated order, with
$k>10^8$. Put
\[
 H=1000h,\qquad T=\ceil H,\qquad J=\floor{\rho T},\qquad
 j_0=\floor{J/2}.
\]
We adapt the digit coordinates of \cite[\S4.2]{ABC} and
\cite[\S7.2]{OAI} to the four projected coordinates of the
curve. An integer label $z$ has $f=4(k+1)+4$ components, namely
$\theta$, the digits $d_{ia}$ for $0\le i\le3$, $0\le a\le k$,
and $u,w_1,w_2$. Define the polynomials
\begin{equation}\label{eq:digits}
             X_i(z)=\sum_{a=0}^k d_{ia}\theta^a .
\end{equation}
Require the two exact integer equalities
\begin{equation}\label{eq:aux-label}
            f_j(X(z))=u^{1000}w_j\qquad(j=1,2).
\end{equation}
At the target $z_*$ take $\theta=\ceil{\exp(h/k)}$ and signed
digits representing the $X_i^*$.
Indeed $P_s=o(h/k)$ along the sequence, so~\eqref{model:height}
gives
\[
 |X_i^*|\le e^{h+P_s}<\theta^{k+1}.
\]
Use the base-$\theta$ digits of $|X_i^*|$, each multiplied by the
sign of $X_i^*$, so $|d_{ia}|<\theta$.
Take $u=w_1=w_2=0$. This gives
$\log^+\|z_*\|_\infty\le h/k+O(1)$.

At a label the Witt expansion in $Z=(Z_0,Z_1)$ tests the
certificate. A separate ordinary expansion produces matrix columns.
Its variables are a copy $z'$ of the label, a cone point $Y$ and
two scalars $b=(b_0,b_1)$.
We write $u_0$ for the first Witt component of $u$ and $u'$ for
the corresponding ordinary variable. Evaluate~\eqref{eq:digits}
using Witt arithmetic and write
\[
      X_i(Z)=(U_i,V_i),\qquad U_i^p=X_i(Z_0^p).
\]
The polynomials $U_i,V_i$ have weighted degrees at most $k+1$
and $(k+1)p$, respectively, and $V_i$ is affine-linear in $Z_1$.
These assertions follow from the formulas for Witt addition
and multiplication.

\subsection{The six errors}
With the representatives of Proposition~\ref{prop:representatives}
and the integer $c$ from~\eqref{model:bezout}, set
\begin{equation}\label{eq:pair}
      P_a=cA_0,\qquad P_b=Y_0^m(b_0 A_0+b_1 A_1).
\end{equation}
They have the same nonzero value at $Z=z_*$, $Y=Y_*$, $b=b^*$,
where integer Witt centers are understood throughout. We have
\begin{equation}\label{eq:diff}
 P_a-P_b=A_0(c-b_0Y_0^m-b_1Y_1^m)
                +b_1(Y_1^mA_0-Y_0^mA_1).
\end{equation}
Define
\begin{equation}\label{eq:six}
 \begin{aligned}
 e_i&=X_i(Z_0^p)-Y_i &&(0\le i\le3),\\
 e_4&=u_0^p,\qquad
 e_5=c-b_0Y_0^m-b_1Y_1^m .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:six}
There is a single polynomial identity, with coefficients in
$R_p[1/\Lambda][b]$,
\begin{equation}\label{eq:remainder}
                 P_b-P_a=\sum_{i=0}^5 L_i e_i+R_{\rm err},
\end{equation}
such that $R_{\rm err}$ vanishes through Witt weight $p/1000$
at every label satisfying~\eqref{eq:aux-label}. Each term on
the right has degree at most one in $Z_1$, degree at most
$P_s p$ in $Z_0$, and ordinary numerator degree and exponent
of $\Lambda$ in the denominator at most $P_s$.
\end{lemma}

\begin{proof}
Use~\eqref{eq:diff} and Lemma~\ref{lem:membership}. It remains
to treat the two second components and the products of $l$ first
components of the equations. Define $\epsilon_j$ in the Witt ring by the identity
\[
           f_j(X(Z))=u^{1000}w_j+\epsilon_j.
\]
At every allowed center the vector $\epsilon_j$ is zero.
By the observation after Definition~\ref{input:jets}, the slots of
$\epsilon_j$ after translation have minimum weights $1$ and $p$
or higher. Write $a_j=u^{1000}w_j$ in the Witt ring. The terms
in question are
\[
 \begin{aligned}
 f_j^{[1]}(U,V)&=a_{j,1}+\epsilon_{j,1}
 -\sum_{i=1}^{p-1}\frac{\binom pi}{p}
          a_{j,0}^{p-i}\epsilon_{j,0}^i,\\
 a_{j,1}&=u_0^{1000p}w_{j,1}
       +1000u_0^{999p}u_1w_{j,0}^p .
 \end{aligned}
\]

Put $r_p=\floor{p/1000}$. Discard $\epsilon_{j,1}$ and all
terms with more than $r_p$ factors $\epsilon_{j,0}$, counting both
indices $j$ in a product. These terms vanish through weight $p/1000$.
Every remaining correction in the sum contains $u_0^{1000(p-i)}$
with $i\le r_p$. In a product of $l$ first components at least
$l-r_p$ factors contribute $u_0^{1000}$. Since
\[
 1000(l-r_p)\ge 4p-1000\ge p
\]
for large $p$, all the retained terms are divisible by $e_4=u_0^p$.

These deletions are made in the polynomial formulas before
specializing the center. Divide the retained terms by $u_0^p$
and define $R_{\rm err}$ by the resulting identity. Each
second component enters linearly, and the first components
contain no $Z_1$. The degree bounds follow from
Lemma~\ref{lem:membership} and the fixed digit length.
\end{proof}

\subsection{Amplification and separation of the ordinary variables}
We use the binomial truncation of \cite[\S7.6]{OAI} and the
separation of Taylor coordinates in \cite[\S4.6]{ABC}. Here
the difference in~\eqref{eq:remainder} contains six extra terms.
We retain their contributions in a third polynomial $\Psi_e$.
Put $M=5000J$ and set
\begin{equation}\label{eq:amplify}
 \Phi_a=\sum_{j=0}^M\binom{T}{j}P_a^{T-j}(P_b-P_a)^j,
 \qquad \Phi_b=P_b^T .
\end{equation}
In $\Phi_a$ each product contains at most $M$ copies of $P_b$.
This limits the contribution of the factor $Y_0^m$ and of the
variables $b$ to the target height. The omitted tail starts at
order $M+1$, which will supply the powers of the errors.

\begin{lemma}\label{lem:product}
There are polynomials $\Psi_a,\Psi_b,\Psi_e$ in $Z,z'$ with
ordinary coefficients in $R_p[1/\Lambda][b]$ such that
\begin{equation}\label{eq:product}
                       \Psi_a\equiv\Psi_b-\Psi_e .
\end{equation}
The congruence holds at every label $z$ satisfying
\eqref{eq:aux-label}, under $Z=z+\xi$ in the Witt group and
$z'=z+v$ in ordinary coordinates, through Witt weight $\rho Tp$
in $\xi$ and total degree $J$ in $v$ separately. It is an
identity in the remaining variables $Y,b$. The polynomials have
the following additional properties.
\begin{enumerate}
\item Each Witt degree is at most $2Tp$, and $\Psi_a$ has
nonzero value at the target center.
\item $\Psi_b$ has the factor $Y_0^{mT}$. The first two
polynomials have no denominators in the ordinary variables.
\item $\Psi_e$ is a sum of six terms, the $i$th divisible by
$E_i^{3J}$, where
\begin{equation}\label{eq:ordinary-errors}
 \begin{aligned}
 E_i&=X_i(z')-Y_i &&(0\le i\le3),\\
 E_4&=u',\qquad E_5=c-b_0Y_0^m-b_1Y_1^m .
 \end{aligned}
\end{equation}
After removing these factors the ordinary numerator degrees
and powers of $\Lambda$ in the denominators are at most $P_s T$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the tail $\Phi_b-\Phi_a$ expand each power of $P_b-P_a$
using~\eqref{eq:remainder}. Delete products containing more
than $1000\rho T$ copies of $R_{\rm err}$. The resulting
polynomial $\Phi_e$ agrees with the tail on the required Witt
jets. In a retained product the number of factors from the six $e_i$ is
at least
\[
 M+1-\floor{1000\rho T}\ge 4000J-999>6\cdot10J
\]
for large $T$, since $J\le\rho T<J+1$. Hence some $e_i$ occurs
at least $10J$ times. Assign the product
to one such index. All three polynomials have degree at most
$T$ in $Z_1$. For $\Phi_e$ the $Z_0$-degree is at most
$P_s Tp$ and the ordinary numerator degrees and denominator
exponents are at most $P_s T$.

In each polynomial separate powers of the base slots into
multiples of $p$ and remainders. Keep the chosen $e_i^{10J}$
intact when doing this for $\Phi_e$. We obtain terms
\[
                   m'(Z)Q_0(Z_0^p,Y,b),
\]
where the individual $Z_0$-exponents of $m'$ are less than $p$.
Use the formal expansion
\[
 Q_0(z'+w,Y,b)=\sum_\alpha Q_\alpha(z',Y,b)w^\alpha,\qquad
 w=Z_0^p-z'.
\]
The coefficients here are obtained by binomial expansion, with no
division by factorials. On the product jets $w=\xi_0^p-v$, since
the label reduces to $\F_p^f$. A surviving monomial can use at
most $\floor{\rho Tp/p}=J$ factors from $\xi_0^p$ and at most
$J$ from $v$. Keeping $|\alpha|\le2J$ therefore preserves both
jets and gives~\eqref{eq:product}.
The Witt degree is at most
\[
                    Tp+f(p-1)+2Jp\le 2Tp
\]
for sufficiently large $T$. In the expansion a term of order
at most $2J$ can use positive-order coefficients from at most
$2J$ of the selected factors. This leaves at least $8J$ copies
of $E_i$ in its constant factors, more than needed. The factor
$Y_0^{mT}$ of $\Phi_b$ remains unchanged. Finally the constant
term of $\Phi_a$ at the target is $P_a^T\ne0$.
\end{proof}

\section{Integer matrices at the target}\label{sec:target}

We add a third list of rows to the Taylor matrices
of~\cite[\S4.3]{ABC} and~\cite[\S7.5]{OAI}. These rows represent
the error polynomial and vanish at the target to the required
order. Their denominators therefore do not affect the target
norms, but the rows still count towards $r/d_0$.

A standard basis element $s_a$ of $R_a$ is a monomial in
$x_0,x_1$ times one of the $u_\nu$ in
Proposition~\ref{model:data}. We suppress its multiplicity index.
For ordinary monomials put
\begin{equation}\label{eq:cost}
 \omega\big((z')^I b^\beta s_a(Y)\big)
              =|I|/k+110|\beta|+a.
\end{equation}
The cost of a polynomial is the maximum over its nonzero
monomials. It records the coefficient of $h$ in the target height
estimate. Each digit contributes at most $h/k+O(1)$, each $b_i^*$
at most $100h+P_s$ by~\eqref{model:bezout}, and $s_a(Y_*)$ at most
$a(h+P_s)$. The weight $110$ allows slack. Witt variables do not
enter this cost.

\begin{lemma}\label{lem:cost}
The cost of $\Psi_a$ is at most $99.96T$. The cost of
$\Psi_b/Y_0^{mT}$ is at most $211T$.
\end{lemma}

\begin{proof}
Consider $U^\alpha V^\epsilon s_j(Y)$ in~\eqref{eq:A}.
The digit substitution gives $Z_0$-degree at most
$(k+1)(|\alpha|+p|\epsilon|)$. Only the multiples of $p$ in
the exponents transfer to $z'$, and expansion about $z'$ does
not increase the transferred degree. The resulting cost is at most
\[
 j+\frac{k+1}{kp}(|\alpha|+p|\epsilon|)
 \le(1+1/k)(m-q/p).
\]
For a product, add the degree bounds before dividing by $p$.
This accounts for carries between factors. The scalar $c$ adds
no cost, while $P_b$ adds at most $m+110$ per representative.
In $\Phi_a$ there are at most $5000J$ such copies, so the
cost divided by $T$ is at most
\[
      (1+1/k)(m-q/p)+(m+110)5000\rho<99.96 .
\]
In $\Phi_b$ the factor $Y_0^{mT}$ has already been set aside,
leaving cost at most $T((1+1/k)(m-q/p)+110)$.
\end{proof}

\subsection{Rows and columns}
Use the following three disjoint lists of ordinary row functions.
In each list a given basis monomial occurs once for each specified
prefactor, independently of the number of ways a product can
produce it.
\begin{enumerate}
\item All monomials in~\eqref{eq:cost} of cost at most $99.97T$.
\item $Y_0^{mT}$ times all such monomials of cost at most $220T$.
\item For each $0\le i\le5$, use
\[
        E_i^{3J}\Lambda^{-NT}(z')^I b^\beta s_a(Y),
        \qquad |I|+|\beta|+a\le N'T .
\]
Here $N,N'\le P_s$ are positive integers. Take $N$ large
enough for the common denominator in Lemma~\ref{lem:product},
then take $N'$ large enough for the numerators after passage to
that denominator, allowing another $j_0$ ordinary degrees.
\end{enumerate}
The bounds for $N,N'$ follow from the degree estimates before
any certificate prime is chosen. All these functions belong to
$R[1/\Lambda][z',b]$ over $\Q$.

Write $v,w,\tau$ for the increments in $z',b,Y$, respectively,
using the two cone directions of~\eqref{model:jets} for $\tau$.
For an ordinary row function $F$ put
\[
 \mathcal J_*F=(\mathcal T_{j_0}F)(z_*+v,b^*+w)
          \pmod{(v,w,\tau)^{j_0+1}},
\]
where $\mathcal T_{j_0}$ acts on the $Y$ coefficients. Since
$\Lambda(Y_*)\ne0$, the Taylor series of $\Lambda$ is a unit
and the map extends to the localization.
A column records one coefficient $[v^\alpha w^\beta\tau^\eta]$
with $|\alpha|+|\beta|+|\eta|\le j_0$ in $a_0=f+4$ directions.
Every third-list row vanishes
through that order by~\eqref{eq:ordinary-errors} and
\eqref{model:bezout}.

Let $S_1$ have these entries on the first list and zeros elsewhere.
Let $S_2$ use the other two lists, with zeros on the first list.
Multiply all rows of both matrices by the same positive integer
$L_0$ to clear denominators. We henceforth include this factor
in the definition of the matrices. By Lemma~\ref{model:jetbound}
one can choose it so that
\begin{equation}\label{eq:denom}
       \log L_0\le TP_s+O(T\log(T+2)).
\end{equation}
Indeed, we may take $L_0=j_0!\,M_{\rm tab}^{Cj_0}$ for a
sufficiently large absolute integer $C$. The same denominator
works after removing the common power of $X_0^*$ below, since a
term of order $j_0$ uses at most $j_0$ differentiations in total.
The third list contributes only zeros at the target.

\begin{proposition}\label{prop:target}
The two matrices are integral, have disjoint row supports and
have full column rank. If $r$ is the row count and $d_0$ is the
column count, then
\begin{equation}\label{eq:aspect}
 d_0=\binom{j_0+a_0}{a_0},\quad
 r\le P_s T^{a_0},\quad r/d_0\le P_s,\quad \log r\le H .
\end{equation}
They satisfy
\begin{equation}\label{eq:saving}
 \begin{split}
 \log\max_a\|S_a\|_\infty&\le3TH,\\
 \sum_{v\ {\rm of}\ \Q}\min_{a=1,2}\log\|S_a\|_v&\le-\zeta TH ,
 \end{split}
\end{equation}
where each local norm is the maximum entry norm and
$|p|_p=p^{-1}$.
\end{proposition}

\begin{proof}
Polynomials of total degree at most $j_0$ in $z',b,Y_0,Y_1$
span all the ordinary jets. This follows from the invertible
linear part in~\eqref{model:jets}. These polynomials are available
in each of the first two lists before multiplication by its
prefactor. The prefactor of the second list is a unit in the
jet ring at the target. This proves the rank assertion.

Let $t=\ceil{C_sT}$ with $1\le C_s\le P_s$ large enough to bound
$|I|+|\beta|+a$ in all three lists, before the prefactors. For
each of the eight prefactors there are at most $\binom{t+f+2}{f+2}$
monomials in $z',b$. By~\eqref{model:dimension},
\[
 r\le 8\binom{t+f+2}{f+2}\bigl(1+D(t+1)^2\bigr)
       \le P_s T^{f+4},\qquad
 d_0\ge \frac{j_0^{f+4}}{(f+4)!}.
\]
The two cone directions contribute exactly the two powers of $T$
needed to match the column count. Since $j_0\ge\rho T/3$ for large
$T$ and $f$ is fixed, $r/d_0\le P_s$. Also
$\log r\le\log P_s+(f+4)\log T\le H$ along our sequence.

For a monomial of cost $\omega$ in the first two lists, including
its prefactor, the logarithm of the maximum absolute value of the
cleared coefficients is at most
\[
       (\omega+6j_0)h+TP_s+O(T\log(T+2)).
\]
Use \eqref{model:jetcost}, the bound $h/k+O(1)$ for the digit
heights, \eqref{model:bezout} and the ordinary binomial expansion.
In particular
\[
       \log\|S_1\|_\infty\le99.98Th,\qquad
       \log\|S_2\|_\infty\le400Th .
\]
Write $\mathcal J_*Y_0=X_0^*+N_0$, where $N_0^{j_0+1}=0$.
The binomial expansion gives
\[
 \mathcal J_*(Y_0^{mT})=(X_0^*)^{mT-j_0}
 \sum_{j=0}^{j_0}\binom{mT}{j}(X_0^*)^{j_0-j}N_0^j .
\]
After clearing denominators, $(X_0^*)^{mT-j_0}$ therefore divides
every entry of $S_2$. The finite places contribute at most
$-(mT-j_0)\log|X_0^*|$ on using $S_2$, and at infinity we may
use $S_1$. The resulting upper bound is
\[
      99.98Th-(100T-j_0)h<-\zeta TH .
\]
This proves~\eqref{eq:saving}.
\end{proof}

\section{Simulation at the auxiliary primes}\label{sec:simulation}

Following~\cite[\S7.5]{OAI}, we translate from $z_*$ to a small
label $z_\ell$ and lift a linear functional on a common basis.
Using one lift across all three lists preserves the identities
needed for the certificate.

\subsection{Choice of primes and labels}
Fix a power of two $Q\ge\max(2,f)$. For a sufficiently large
absolute constant $A_1$ take
\begin{equation}\label{eq:n}
 n=Q^2\ceil{\frac{A_1(1+\log(s+2))}{Q^2}},
 \qquad \mathcal X=nB .
\end{equation}
By~\eqref{eq:aspect} we can ensure that $\log(r/d_0)\le n$.
Increase $A_1$ so that the fixed polynomial factors $P_s$ in
the estimates below are at most $e^{\mathcal X}$. This is possible
because $B,k,f$ and the constants in the row counts have already
been fixed. Along the sequence of Section~\ref{sec:labels} we have
\begin{equation}\label{eq:separation}
        H\ge e^{100000\mathcal X},\qquad
        P_s\log H\le e^{-500\mathcal X}H .
\end{equation}
Indeed $\mathcal X=O(1+\log(2+s))$, so $e^{c\mathcal X}\le P_s$
for each fixed $c$. In particular
$e^{500\mathcal X}P_s\log H/H\to0$, since $\log H\le\sqrt H$
eventually and $H$ dominates every fixed polynomial in $s$.

Choose $\ceil{e^{901\mathcal X}}$ distinct primes $\ell$ with
\begin{equation}\label{eq:prime}
            e^{-400\mathcal X}H\le\log\ell\le e^{-399\mathcal X}H ,
\end{equation}
avoiding the prime divisors of
$M_{\rm tab} L_0 J!\Lambda(Y_*)$.
Put $A=e^{-400\mathcal X}H$, $B'=e^{-399\mathcal X}H$ and
$N_{\rm bad}=M_{\rm tab}L_0J!|\Lambda(Y_*)|$. Every excluded
prime costs at least $A$ in $\log N_{\rm bad}$. By
Proposition~\ref{model:data} and~\eqref{eq:denom},
\[
 \#\{\ell\mid N_{\rm bad}:\log\ell\ge A\}
 \le\frac{\log N_{\rm bad}}{A}
 \ll e^{400\mathcal X}(P_s+\log(T+2)).
\]
By Bertrand's postulate the disjoint intervals
$(2^j,2^{j+1}]$ contained in $[e^A,e^{B'}]$ supply at least
$(B'-A)/\log 2-2$ primes.
In view of~\eqref{eq:separation} there are enough primes, all
larger than $T$.

For each $\ell$ let $u=\ell^2$ and choose least nonnegative
representatives $\widetilde X_i$ of $X_i^*$ modulo $\ell^{2002}$.
The integers
\[
             w_j=f_j(\widetilde X)/\ell^{2000}
\]
are divisible by $\ell^2$. Replace $\theta$ and the digits with
$a\ge1$ by their least nonnegative representatives modulo $\ell^2$.
Writing $\widetilde\theta,\widetilde d_{ia}$ for these residues,
set
\[
 \widetilde d_{i0}=\widetilde X_i-
       \sum_{a=1}^k\widetilde d_{ia}\widetilde\theta^a,\qquad
 |\widetilde d_{i0}|\le\ell^{2002}+k\ell^{2(k+1)} .
\]
Then $X_i(z_\ell)=\widetilde X_i$ exactly and
$\widetilde d_{i0}\equiv d_{i0}^*\pmod{\ell^2}$, where $d_{i0}^*$
is the target digit. There is no digit range constraint in
\eqref{eq:aux-label}. This construction gives
\begin{equation}\label{eq:small-label}
 \begin{aligned}
 f_j(X(z_\ell))&=u^{1000}w_j,\qquad z_\ell\equiv z_*\pmod{\ell^2},\\
 \log^+\|z_\ell\|_\infty&\le P_s(1+\log\ell)\le e^{-390\mathcal X}H .
 \end{aligned}
\end{equation}
In particular the labels can be obtained without finding any
additional rational points on the curve.

\subsection{A common space of coefficients}
Let $\mathcal R_\nu$ denote for the moment the ordinary function in row
$\nu$, including $L_0$ and with positive sign on all three lists.
View it as a polynomial in $z'$ with coefficients in the vector
space $\mathcal V$ over $\Q$ with basis
\begin{equation}\label{eq:common}
       \Lambda^{-NT} b^\beta s_a(Y),
           \qquad |\beta|+a\le N''T ,
\end{equation}
where $N''\le P_s$ is sufficiently large. For the first two
lists this means multiplying the numerator by $\Lambda^{NT}$.
The elements in~\eqref{eq:common} are independent since $R$ is a
domain and we used the full graded basis.
With $t=N''T$, the two variables $b$ and~\eqref{model:dimension}
give
\[
 \dim\mathcal V=\sum_{a=0}^t\binom{t-a+2}{2}\dim R_a
 \le\binom{t+2}{2}\bigl(1+D(t+1)^2\bigr)\le P_sT^4 .
\]
Thus we can use the same basis for every row and every $\ell$.

All coefficients in this basis have a common positive denominator
$M_0$ prime to the selected primes. Both $\log M_0$ and the logarithm
of the maximum coefficient one-norm after multiplication by $M_0$
are at most
\begin{equation}\label{eq:common-cost}
                   TP_s+O(T\log(T+2)).
\end{equation}
Indeed $\Lambda$ has degree and logarithmic coefficient norm
bounded by $P_s$ in the four coordinates, and $c$ has polynomial
bit length by~\eqref{model:bezout}. Expanding the row prefactors,
including the powers of $E_i$, requires at most $P_s T$ factors
from the multiplication table. Lemma~\ref{model:jetbound} gives
the assertion, with a power of $M_{\rm tab}$ for $M_0$.

Write a column as $(\alpha,\gamma)$, where $\alpha$ indexes the
increments in $z'$ and $\gamma$ the increments in $(b,Y)$, with
$|\alpha|+|\gamma|\le j_0$. Denote extraction of the latter
coefficient at $(b^*,Y_*)$ by $\lambda_\gamma$.
Its values on the common basis are $\ell$-integral, meaning
that their reduced denominators are prime to $\ell$. Indeed
$\Lambda(Y_*)$ is a unit at $\ell$ and~\eqref{model:jets}
introduces only the excluded denominators. With $b_{\rm sim}$ as in
Proposition~\ref{input:obstruction} we have
\begin{equation}\label{eq:translate}
 \begin{aligned}
 \relax [v^\alpha]\lambda_\gamma \mathcal R_\nu(z_*+v)
 &\equiv\sum_{\substack{I\ge\alpha\\ |I|\le J}}
    \binom I\alpha (z_*-z_\ell)^{I-\alpha}
    \lambda_\gamma\big([v^I]\mathcal R_\nu(z_\ell+v)\big)\\
 &\hspace{35mm}\pmod{\ell^{b_{\rm sim}}}.
 \end{aligned}
\end{equation}
Here $I\ge\alpha$ is coordinatewise and
$\binom I\alpha=\prod_j\binom{I_j}{\alpha_j}$.
This is the binomial expansion at $z_\ell$ with increment
$(z_*-z_\ell)+v$. For $|I|>J$ the omitted term has valuation at least
\[
 2(|I|-|\alpha|)\ge 2(J+1-j_0)\ge J+1>b_{\rm sim},
\]
since $z_*-z_\ell$ is divisible by $\ell^2$ in every coordinate
and $e^{-10\mathcal X}<\rho/2$.

For fixed $\ell,(\alpha,\gamma),I$ put
$\lambda=\binom I\alpha(z_*-z_\ell)^{I-\alpha}\lambda_\gamma$.
For each basis element $u$ in~\eqref{eq:common}, set
\[
 t_u\equiv M_0^{-1}\lambda(u)\pmod{\ell^{b_{\rm sim}}},\qquad
 0\le t_u<\ell^{b_{\rm sim}},\qquad
 \mu_{\ell,\alpha,\gamma,I}(u)=M_0t_u .
\]
Extend $\mu_{\ell,\alpha,\gamma,I}$ by linearity. Since
$\ell\nmid M_0$, the lift preserves the congruence and is integral
on combinations with coefficients in $M_0^{-1}\Z$. Lifting entries
independently could destroy the row identities.

Set $\varepsilon_\nu=1$ on the first list and $-1$ on the other two.
Define
\begin{equation}\label{eq:simulation}
 (D_\ell)_{\nu,(\alpha,\gamma)}
   =\varepsilon_\nu\sum_{\substack{I\ge\alpha\\ |I|\le J}}
       \mu_{\ell,\alpha,\gamma,I}
                \big([v^I]\mathcal R_\nu(z_\ell+v)\big).
\end{equation}
This is integral by construction. Formula~\eqref{eq:translate}
gives $D_\ell\equiv S_1-S_2\bmod\ell^{b_{\rm sim}}$.
There are at most $\binom{J+f}{f}$ summands per entry.
The lift contributes $b_{\rm sim}\log\ell$ after the factor
$M_0$ is absorbed in~\eqref{eq:common-cost}. Translation of a
monomial $(z')^I$ multiplies its coefficient one-norm by at most
$(1+\|z_\ell\|_\infty)^{|I|}$, with $|I|\le P_s T$. Thus
\[
 \begin{aligned}
 \log^+\|D_\ell\|_\infty
 &\le b_{\rm sim}\log\ell+
 P_s T\bigl(1+\log T+\log(1+\|z_\ell\|_\infty)\bigr)\\
 &\le e^{-150\mathcal X}TH
 \end{aligned}
\]
by~\eqref{eq:separation}, \eqref{eq:prime} and~\eqref{eq:small-label}.
This proves conditions \textup{(ii)} and \textup{(iii)} of
Proposition~\ref{input:obstruction}, taking one index for each
chosen prime.

\section{The polynomial certificates}\label{sec:certificates}

With all integer data fixed, we apply the coefficient pairing
of~\cite[Lemma~4.2]{ABC} and~\cite[Lemma~7.4]{OAI} to our three lists.

\begin{proposition}\label{prop:certificate}
For every sufficiently large good prime $p\equiv1\pmod4$, the
matrices of Sections~\ref{sec:target} and~\ref{sec:simulation}
admit a polynomial matrix $G$ as in~\eqref{input:certificate}
of weighted degree at most $(2+\rho)Tp$.
\end{proposition}

\begin{proof}
Take $p$ large enough to preserve all the displayed bases, the
nonvanishing conditions at the target, and the denominators used
in the preceding constructions. In particular the reduction of
$\mathcal V$ has the basis~\eqref{eq:common} over $\F_p$.
We may initially work over $\overline{\F}_p$.

We construct each row of $G$ by inverting $\Psi_a$ in the product
of the two jet rings at the target.
Put $u=\rho Tp$ and let $t=(v,w,\tau)$ denote the $a_0$ ordinary
increments of Section~\ref{sec:target}. We work in
\[
 \mathcal B=\mathcal J^W_u\otimes_{\F_p}
     \F_p[t]/(t)^{j_0+1},
\]
extending scalars as needed. The two cutoffs are independent, so
$\mathcal B$ is free over $\mathcal J^W_u$ on the $d_0$ monomials
$m_\delta=t^\delta$, $|\delta|\le j_0$. Here $\Psi_e=0$ since
each $E_i$ vanishes at the center and $3J>j_0$.

By Lemma~\ref{lem:product}, $\Psi_a=c_0+N_a$ in $\mathcal B$ with
$c_0$ a nonzero scalar and $N_a$ of zero constant term. Since every
increment has weight or degree at least one,
\[
 N_a^{\floor u+j_0+1}=0,\qquad
 \frac{m_\delta}{\Psi_a}=\frac{m_\delta}{c_0}
       \sum_{j=0}^{\floor u+j_0}(-N_a/c_0)^j .
\]
Inverse Witt translation preserves weighted degree, and
\eqref{model:jets} is surjective in ordinary degrees up to $j_0$.
Thus $m_\delta/\Psi_a$ has a representative $V_\delta(Z,z',b,Y_0,Y_1)$
of Witt degree at most $u$ and ordinary degree at most $j_0$.

For the three lists $\mathcal I_1,\mathcal I_2,\mathcal I_3$,
choose the entries of row $\delta$ of $G$ by expanding
\begin{equation}\label{eq:expansions}
 \sum_{\nu\in\mathcal I_j}G_{\delta\nu}\mathcal R_\nu=
 \begin{cases}
   V_\delta\Psi_a,&j=1,\\
   V_\delta\Psi_b,&j=2,\\
   -V_\delta\Psi_e,&j=3 .
 \end{cases}
\end{equation}
By Lemma~\ref{lem:cost} the first two lists allow the extra cost
$110j_0$. The factor $Y_0^{mT}$ is preserved, and $N'$ allows the
extra degree in the third list. Divide the expansion coefficients
by $L_0$ since it is included in $\mathcal R_\nu$. Their Witt
degree is at most $u+2Tp=(2+\rho)Tp$.

At the target only the first list contributes to $GS_1$. For any column $\eta$,
coefficient extraction in $\mathcal B$ gives
\[
 J^W_{z_*,u}\bigl((GS_1)_{\delta\eta}\bigr)
 =[t^\eta](V_\delta\Psi_a)=[t^\eta]m_\delta
 =\begin{cases}1,&\eta=\delta,\\0,&\eta\ne\delta.\end{cases}
\]
At an auxiliary label the signs in
\eqref{eq:simulation} give
\[
 \sum_\nu G_{\delta\nu}(Z)\varepsilon_\nu \mathcal R_\nu(z_\ell+v)
   =\left.V_\delta(\Psi_a-\Psi_b+\Psi_e)\right|_{z'=z_\ell+v}.
\]
By~\eqref{eq:product} and~\eqref{eq:small-label} this vanishes
through weight $\rho Tp$ at $z_\ell$ and ordinary order $J$ in $v$.
Denote the displayed sum by $F_{\delta,\ell}(Z,v)$. Every
$[v^I]F_{\delta,\ell}$ with $|I|\le J$ has coefficients in the
reduction of $\mathcal V$. Hence~\eqref{eq:simulation} gives
\[
 J^W_{z_\ell,u}\bigl((GD_\ell)_{\delta,(\alpha,\gamma)}\bigr)
 =\sum_{\substack{I\ge\alpha\\|I|\le J}}
 \mu_{\ell,\alpha,\gamma,I}\bigl([v^I]J^W_{z_\ell,u}F_{\delta,\ell}\bigr)
 =0 .
\]
Here the functional acts on the ordinary coefficients and commutes
with Witt translation. This is where using the same lift on all
rows is essential.
Finally the requirements on the coefficients of $G$ form a finite
linear system over $\F_p$. Solvability over the algebraic closure
implies solvability over $\F_p$ by row reduction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:height}]
For each sufficiently late term of the assumed sequence,
\eqref{eq:n} and~\eqref{eq:separation} ensure the parameter and
height conditions of Proposition~\ref{input:obstruction}. The digit
bound gives $\|z_*\|_\infty\le e^{2H/k}$. Equations~\eqref{eq:aspect}
and~\eqref{eq:saving} give the dimension and norm bounds. The
simulation gives conditions \textup{(ii)} and \textup{(iii)}.
Proposition~\ref{prop:certificate} gives \textup{(iv)}, since there
are infinitely many primes $1\bmod4$ and we have excluded only
finitely many for the fixed data. Thus all four conditions of
Proposition~\ref{input:obstruction} hold, a contradiction.

The order of choices matters for the complexity bound. The ratio
$r/d_0\le P_s$ allows $n=O(1+\log(2+s))$, so the threshold
$e^{100000Bn}$ is polynomial in $s$. The certificate primes $p$
serve only in the contradiction and need not be found by the
decision algorithm. Hence one absolute polynomial bounds $h$ for
all the smooth points under consideration. Equation~\eqref{model:height} transfers
this bound to the original plane coordinates, and the resultant
bound of Section~\ref{sec:labels} covers the singular points.
Increasing the exponent gives~\eqref{eq:height}.
\end{proof}

\section{Curves of genus zero and one}\label{sec:low}

Even for a conic, the smallest integral solution may require
exponentially many bits. We can afford to test a candidate of this
size, but enumerating all integers of that bit length would take
doubly exponential time. In genus zero we restrict the denominator
of a rational parametrization and use continued fractions in the
remaining Thue case. In genus one we recover a coordinate from an
algebraic integer of small norm.

\begin{theorem}\label{low:decision}
There is a deterministic algorithm that, given $f\in\Z[X,Y]$ of
dense bit length $s$, uses $2^{s^{O(1)}}$ bit operations and answers
\textsc{Yes} only if $f$ has an integral zero. If $f$ is absolutely
irreducible of geometric genus zero or one, the algorithm answers
\textsc{Yes} whenever such a zero exists.
\end{theorem}

In this section a polynomial bound means $(2+s)^{O(1)}$ and a single
exponential bound means $2^{(2+s)^{O(1)}}$. We write $h$ for the
absolute logarithmic Weil height. If the primitive minimal polynomial
of an algebraic number $\alpha$ is $a\prod_{j=1}^m(T-\alpha_j)$
with $a>0$, then
\[
 h(\alpha)=\frac{1}{m}\left(\log a+
       \sum_{j=1}^m\log\max\{1,|\alpha_j|\}\right).
\]
In particular, $h(p/q)=\log\max\{|p|,|q|\}$ in lowest terms.

For a nonzero polynomial $P$ over $\Q$, its projective height
$h_{\rm proj}(P)$ is the logarithmic height of its coefficient
vector, viewed up to a common nonzero scalar. Clear denominators
and divide by the gcd of the resulting coefficients. This gives
a \emph{primitive integral representative} $P_0$, unique up to sign,
with
\[
 h_{\rm proj}(P)=\log\|P_0\|_\infty,\qquad
 \|P_0\|_\infty=\max_i |a_i| \quad\text{if }P_0=\sum_i a_i T^i.
\]
The same convention applies in several variables. Thus each
coefficient of $P_0$ takes $O(1+h_{\rm proj}(P))$ bits. In a fixed
number of variables, polynomial bounds on degree and projective
height therefore let us enumerate all possible $P_0$ in single
exponential time.

For a line $aX+bY+c=0$ we test $\gcd(a,b)\mid c$. For the
completeness argument, suppose henceforth that $f$ is absolutely
irreducible of degree $d\ge2$. At a singular point both partial
derivatives $f_X$ and $f_Y$ vanish. Since $f$ is coprime to each
nonzero partial derivative, elimination and the root bound as in
Section~\ref{sec:labels} give polynomial bit lengths for both
coordinates of every integral singular point. We include a direct
search up to this bound on every input. It remains to account for
smooth integral points.

\subsection{Rational parametrizations and their denominators}

Poulakis and Voskos~\cite{PV} gave an algorithm for determining
the integral points on a curve of genus zero. For the decision
problem we need uniform bounds on the size of a parametrization
and on the cost of searching its parameters. We prove the first
bound here and use~\eqref{low:resultant} for the second.

Version~3 of this paper~\cite[p.~33]{ZXvthree} used
Poulakis~\cite[Theorem~2.3 and \S5.2]{Poulakis}. We give an independent
proof because we found three errors in the printed argument.
On \href{https://matwbn.icm.edu.pl/ksiazki/aa/aa86/aa8615.pdf\#page=34}{p.~84}
of~\cite{Poulakis} the displayed divisor pulls back to
$-\operatorname{div}(x-a)$, so the inverse formula used in the height
estimate should read $x-a=c/(\phi\circ\Omega)$.
On \href{https://matwbn.icm.edu.pl/ksiazki/aa/aa86/aa8615.pdf\#page=35}{p.~85},
in case~(ii) with $\alpha=\beta=0$ and $\delta\ne0$, setting
$(y,z)=(0,1)$ gives $x=-\zeta/\delta$, correcting the sign.
On \href{https://matwbn.icm.edu.pl/ksiazki/aa/aa86/aa8615.pdf\#page=37}{p.~87},
the formulas in the proof of Lemma~5.2 for $X^2+Y^2=1$ with
base point $(1,0)$ and $T=1$ give $(1/2,1/2)$, off the conic.

\emph{Bounded parametrization.}
Write $f=\sum f_{ij}X^iY^j$ and suppose the curve has genus zero
and a smooth rational point.
We construct the normalization map $[A:B:C]$ over $\Q$ by integral
binary forms of degree $n=d$ and polynomial coefficient bit length.

Let $X_0$ be the smooth projective normalization and use the monic model
$F(x,y)=0$ of Section~\ref{sec:model}. For a regular vector field
$D$ on $X_0$, the function $D(x)$ is regular over the finite line
and has pole order at most $b+1$ at a pole of $x$ of order $b$.
Thus the trace formula in the proof of Lemma~\ref{model:forms},
with $u=D(x)$ and $b+1\le2b$, gives
\[
 D(x)=P/F_y,\qquad \deg P\le d+1,\quad\deg_y P<d .
\]
Conversely, $D(x)$ determines a rational derivation. In a local
parameter $z$ its coefficient is $P/(F_y\,dx/dz)$, so regularity
amounts to $\operatorname{ord}_q P\ge
\operatorname{ord}_q F_y+\operatorname{ord}_q dx$ at every branch $q$.
It suffices to test the zeros of $F_y$ and the points at infinity.
Since the zero divisor of $F_y$ has degree at most $d(d-1)$
and $P$ has pole order at most $(d+1)b$, only $O(d^2)$ coefficients
per branch are needed. The same power series
bounds and Galois descent by minors therefore give a $\Q$-basis
with integral numerators $P_0,P_1,P_2$ of polynomial bit length.

Since $X_0\simeq\PP^1$ over $\Q$, its tangent bundle is
$\cO_{\PP^1}(2)$. Thus $[P_0:P_1:P_2]$ at the generic point gives
the anticanonical embedding as a smooth conic. Its primitive equation
$Q=0$ has polynomial bit length by taking the unique relation
among the six products $P_iP_j$ modulo $F$, using minors.
Here and below, reduction in $y$ takes polynomially many steps,
each increasing the coefficient bit length by at most
$O(1+\log\|F\|_1)$, where $\|F\|_1$ is the sum of absolute coefficients.

Put $H=\|Q\|_\infty$ and choose a nonzero integral zero $p$ minimizing
$M=\|p\|_\infty$. Fix $k$ with $|p_k|=M$. We show $M<30H$. Otherwise put
$N=\floor{\sqrt{18H}}+1$, so $18H<N^2<M$. Among the fractional
parts of $(rp_i/M)_{i\ne k}$ for $0\le r\le N^2$, two lie in the
same square of the $N$ by $N$ grid. Subtraction gives
$w=Mu-rp$ with $u\in\Z^3$, $0<r<M$, $w_k=0$ and $\|w\|_\infty<M/N$.
Primitivity excludes $w=0$ and minimality excludes $Q(w)=0$.
Set $B_Q(a,b)=Q(a+b)-Q(a)-Q(b)$ and
$R(u)=Q(u)p-B_Q(p,u)u$. Then $Q(R(u))=0$, $R(w)=M^2R(u)$ and
\[
 0<\|R(u)\|_\infty=M^{-2}\|R(w)\|_\infty
 \le 18H\|w\|_\infty^2/M<M ,
\]
since $R(w)_k=Q(w)p_k\ne0$. This contradicts minimality.

Lines through $p$ cut out a pencil of degree one after removal of $p$.
Thus for the other two indices $i,j$ a parameter is
$[U:V]=[p_kP_i-p_iP_k:p_kP_j-p_jP_k]$.
Writing the original coordinates $X,Y$ as linear forms in $x,y$, solve
\[
 A(U,V)\equiv X C(U,V),\qquad B(U,V)\equiv Y C(U,V)\pmod F
\]
for binary forms of degree $d$. The pullback of a line to the
normalization has degree $d$, so the three plane coordinates give
a solution without common zeros. Every solution is proportional
to it, since their common multiplier has no poles on $\PP^1$.
The equations have polynomial size and bit length by expansion
and monic reduction. The signed minors of $3d+2$ independent rows
after clearing denominators give the required integral triple.

The morphism $[u:v]\mapsto[A(u,v):B(u,v):C(u,v)]$ is birational
onto the projective closure of the curve. Since $\PP^1$ is smooth
and projective, this morphism is the normalization map. It is an
isomorphism over the smooth locus, so every smooth rational affine
point has a parameter $[u:v]\in\PP^1(\Q)$ with
\[
 \gcd(u,v)=1,\qquad C(u,v)\ne0,\qquad
 (x,y)=\left(\frac{A(u,v)}{C(u,v)},\frac{B(u,v)}{C(u,v)}\right).
\]

We need only the existence of one such triple. Write $P_s$ for a
polynomial bound as in Section~\ref{sec:model}, enlarging it as
needed. For fixed $n\le P_s$ and coefficient bit bound $b\le P_s$,
there are at most $2^{O((n+1)b)}$ triples to test. We require
$C\not\equiv0$ and $\sum f_{ij}A^iB^jC^{d-i-j}\equiv0$. This
identity guarantees that every parameter with $C(u,v)\ne0$ gives
a point on the curve, even if the map is not birational.

For each triple seek $0\le k\le n$ with
$R=\operatorname{Res}(A+kB,C)\ne0$, discarding the triple if none
exists. For the normalization map each of the at most $n$ zeros
of $C$ excludes at most one $k$, since $A,B$ do not both vanish
there. The Sylvester matrix has size $2n$ and entries of absolute
value at most $(n+1)2^b$. Hadamard's inequality gives
\[
 \log |R|\le 2n\log\bigl(\sqrt{2n}\,(n+1)2^b\bigr)\le P_s.
\]
At an integral point $C(u,v)$ divides both numerators. The adjugate
of the Sylvester matrix expresses $Ru^{2n-1}$ and $Rv^{2n-1}$ as
integral polynomial combinations of $A+kB$ and $C$. Thus
\begin{equation}\label{low:resultant}
 0\ne C(u,v)\mid\gcd(Ru^{2n-1},Rv^{2n-1})=|R|.
\end{equation}
This leaves at most $2|R|$ denominator values, even when the
parameters themselves have exponentially many bits.

For the factor estimates here and in Section~\ref{sec:model}, recall the Mahler
measure of a nonzero polynomial $P\in\Z[T]$ of degree $d_P$, defined by
\[
 P(T)=a\prod_{j=1}^{d_P}(T-\alpha_j),\qquad
 M(P)=|a|\prod_{j=1}^{d_P}\max\{1,|\alpha_j|\}.
\]
For $0\ne Q\in\Z[T]$ of degree $d_Q$, we use the standard bounds
\[
 \begin{gathered}
 Q\mid P\ \text{in }\Z[T]\quad\Longrightarrow\quad M(Q)\le M(P),\\
 \|Q\|_\infty\le 2^{d_Q}M(Q),\qquad
 M(P)\le\sqrt{d_P+1}\,\|P\|_\infty .
 \end{gathered}
\]

Factor $C$ into primitive irreducible forms over $\Z$, retaining its
content. One can first remove any power of $v$ and then factor
$C(T,1)$ over $\Q$ by~\cite{LLL}. The Mahler measure estimate
above bounds each factor's coefficient bit length by $P_s$.
If $C$ has two nonassociate factors $F,G$ of positive
degree, then~\eqref{low:resultant} bounds both $|F(u,v)|$ and
$|G(u,v)|$ by $|R|$. Enumerate their nonzero values $a,b$ in this
range. The equations $F=a$, $G=b$ have no common curve component,
since the highest homogeneous part of a common factor would divide
both $F$ and $G$. Elimination and the root bound now give polynomial
bit lengths for $u,v$, so direct enumeration suffices.

Suppose next that $C=cF^e$ with $F$ irreducible of degree at most
two. For each nonzero $a$ with $ca^e\mid R$, put $N=|ca^e|$.
Enumerate the residue pairs $(u_0,v_0)$ modulo $N$ for which
$A(u_0,v_0)\equiv B(u_0,v_0)\equiv0\pmod N$. It remains to decide
\[
 F(u_0+Np,v_0+Nq)=a,\qquad (p,q)\in\Z^2.
\]
This equation has polynomial bit length. Use the Euclidean algorithm
in degree one and the deterministic single exponential algorithm of
Lagarias~\cite[Theorem~1.4]{Lagarias} in degree two. There are at most
$N^2\le |R|^2$ residue pairs for each $a$. Any solution gives an
integral point, since the denominator is $ca^e$ and divides both
numerators. Coprimality was needed only to obtain~\eqref{low:resultant}.

\subsection{The irreducible Thue case}

Peth\H{o}~\cite[Theorem~2]{Petho} used continued fractions of the
real roots of a binary form to solve Thue inequalities with a given
denominator bound. We derive that bound from~\cite{BG} and give
the precision needed to replace each root by a dyadic rational.
This lets us count the convergents and bound the bit cost when the
degree varies.

It remains to consider $C=cF^e$ with $F$ irreducible of degree
$r\ge3$. By~\eqref{low:resultant}, the parameter pair satisfies
$0<|F(u,v)|\le |R|$. Put $H_F=\max(3,\|F\|_\infty)$ and
$R_*=\max(3,|R|)$. The bound
of Bugeaud and Gy\H{o}ry~\cite[Theorem~3, (3.3)]{BG} gives
\[
 \log\max(|u|,|v|)
 < 3^{3(r+9)}r^{18(r+1)}
 H_F^{2r-2}(\log H_F)^{2r-1}\log R_*
\]
for every such pair. Since $r,\log H_F,\log R_*$ are polynomially
bounded, we obtain $|u|,|v|<2^{L_{\rm par}}$ for a single exponentially
bounded integer $L_{\rm par}$. We use this bit bound to set the
precision of a root approximation.

Try both orders of the variables and reverse both signs if necessary,
so that $v\ge |u|$ and $v>0$. Write
$F(T,1)=a_r\prod_{j=1}^r(T-\alpha_j)$. Homogeneity gives
\[
 |a_r|\prod_{j=1}^r|u/v-\alpha_j|
 =|F(u/v,1)|=\frac{|F(u,v)|}{v^r}\le\frac{|R|}{v^r}.
\]
The roots are distinct by irreducibility. Put
$\Delta_F=\min_{i\ne j}|\alpha_i-\alpha_j|$. Since Cauchy's bound
gives $|\alpha_j|\le 1+H_F$, the discriminant satisfies
\[
 1\le |\Disc(F(T,1))|
 =|a_r|^{2r-2}\prod_{i<j}|\alpha_i-\alpha_j|^2
 \le H_F^{2r-2}\Delta_F^2(4H_F)^{r(r-1)-2}.
\]
Thus $\delta=(4H_F)^{-r^2}$ is a lower bound for $\Delta_F$ with
$\log(1/\delta)$ polynomially bounded. Choose a root $\alpha$
closest to $u/v$.
For any other root $\alpha_j$ the triangle inequality gives
$\delta\le|\alpha-\alpha_j|\le2|u/v-\alpha_j|$. Hence
\[
 |u/v-\alpha|\le K_F v^{-r},\qquad K_F=|R|(2/\delta)^{r-1}.
\]
For $v\le 4K_F/\delta$ direct enumeration takes single exponential
time, since $\log(K_F/\delta)$ is polynomially bounded. For larger
$v$, the assumption $r\ge3$ gives
$K_F v^{-r}<\min\{\delta/2,1/(4v^2)\}$. The closest root must then
be real, since otherwise its complex conjugate would be equally close.

For each real root $\alpha$ compute a dyadic rational $q$ with
$|\alpha-q|<2^{-2L_{\rm par}-4}$. Since $v<2^{L_{\rm par}}$,
\[
 \left|\frac uv-q\right|
 \le \left|\frac uv-\alpha\right|+|\alpha-q|
 <\frac{1}{4v^2}+2^{-2L_{\rm par}-4}<\frac{1}{2v^2}.
\]
By Legendre's criterion, $u/v$ is a convergent of $q$, that is,
a truncation $[a_0;\ldots,a_j]$ of its simple continued fraction.
We can take $q$ of bit length $O(L_{\rm par})$. The Euclidean
algorithm then gives only $O(L_{\rm par})$ convergents per root.
For each candidate we check that $C(u,v)\ne0$ divides both
numerators and verify the resulting point on the curve.
Root isolation and approximation~\cite[Theorem~5]{MSW}, continued
fractions and verification together cost $(s+L_{\rm par})^{O(1)}$
bit operations per form, hence single exponential time in $s$.

\subsection{A cubic model integral at the points of interest}

The reduction to a Weierstrass equation goes back to Baker and
Coates~\cite{BC}. Schmidt~\cite[Proposition~1 and \S\S5--9]{Schmidt}
sends nonsingular integral points to integral points on a monic
cubic over an extension of degree at most $\deg_Y f$. His bounds
in~\cite[(1.10)--(1.11)]{Schmidt} involve constants depending on
the degree. We follow his choice of functions with poles of orders
two and three at infinity. To recover points on the input curve
we also need a short description of the first coordinate $x=A/B$.
We therefore keep track of the plane forms defining the map.

Let $\nu:X\to\overline C$ be the normalization of the projective
plane curve of genus one. The divisor $H_\infty=\nu^*(Z=0)$ records
the branches at infinity with their intersection multiplicities.
Choose a geometric point $Q$ in its support. Since $\deg H_\infty=d$,
the field of definition $k$ of $Q$ satisfies $[k:\Q]\le d$.

The conductor is the largest ideal of the normalization contained
in the original structure sheaf. It defines an effective divisor
$\Delta$ on $X$ by
\[
 \nu_*\cO_X(-\Delta)
 =\{a\in\cO_{\overline C}:a\,\nu_*\cO_X\subseteq\cO_{\overline C}\}.
\]
By finite duality~\cite[Tag~0AWZ]{Stacks},
$\nu_*\omega_X=\mathcal Hom_{\overline C}(\nu_*\cO_X,\omega_{\overline C})$.
Since $\omega_{\overline C}=\cO_{\overline C}(d-3)$, the conductor
formula gives $K_X\sim(d-3)H_\infty-\Delta$ and
$\deg\Delta=d(d-3)$.

For $i=0,2,3$ put
\[
 m=3(d-2),\qquad D_i=3\Delta+3H_\infty-iQ,\qquad
 3K_X+iQ\sim mH_\infty-D_i .
\]
Thus $H^0(X,3K_X+iQ)$ is represented by plane forms of degree $m$
vanishing along $D_i$, modulo multiples of the plane equation.
Indeed $D_i\ge\Delta$ ensures descent to $\overline C$, and
$H^1(\PP^2,\cO(m-d))=0$ gives the lift to the plane.

At a branch $P$ with multiplicity $r_P$ in $D_i$, impose the
vanishing of the coefficients of $1,t,\ldots,t^{r_P-1}$ in a local
parameter $t$. This gives a matrix with
\[
 \sum_P r_P=\deg D_i=3d(d-2)-i\quad\text{rows and}\quad
 \binom{m+2}{2}\quad\text{columns}.
\]
As in the proof of Lemma~\ref{model:forms}, elimination bounds
the heights of the centers, and the quantitative Eisenstein
theorem~\cite[\S6]{BB} bounds the heights of the first $O(d^2)$
series coefficients by $P_s$. The matrix entries and their minors
therefore have heights at most $P_s$. All branches in $D_i$ occur
with their multiplicities, so the row space is Galois invariant
over $k$. Its reduced echelon form is defined over $k$, even if the
individual branches require larger fields. Solving and passing to
the quotient gives bases over $k$ of coefficient heights at most $P_s$.

Since $K_X\sim0$, Riemann--Roch gives dimensions $1,2,3$ in order.
Choose a basis $F_0,F_1,F_2$ whose initial segments span these spaces.
Dividing by $F_0$ gives functions
\[
 u=F_1/F_0,\qquad v=F_2/F_0,\qquad
 (u)_\infty=2Q,\quad (v)_\infty=3Q,
\]
where $(\cdot)_\infty$ denotes the pole divisor. Indeed a function
with at most a simple pole at $Q$ is constant. The six functions
$1,u,v,u^2,uv,u^3$ have distinct pole orders $0,2,3,4,5,6$ and
form a basis of $H^0(X,6Q)$. Expressing $v^2$ in this basis gives
\[
 v^2=c_3u^3+c_2u^2+c_1u+c_0+(b_1u+b_0)v,\qquad c_3\ne0.
\]
Multiplying by $F_0^3$ gives a linear system modulo the plane
equation, so the same minor bounds apply to its coefficients.
Set $x=c_3u$ and $y=c_3(v-(b_1u+b_0)/2)$. Then
\begin{equation}\label{low:cubic}
 y^2=g(x),\qquad g(T)=T^3+aT^2+bT+c .
\end{equation}
Here $[k(X):k(u)]=2$, and $v\notin k(u)$ by its odd pole order.
Thus $x,y$ generate $k(X)$, and $g$ has distinct roots since a
singular cubic would give a rational model.

To control the denominators of $x$ at integral points, choose
$0\le j\le d$ so that the center $[{-j}:1:0]$ of the
projection $t=X_1+jX_2$ misses $\overline C$. Then $t$ has a pole
at every point above infinity. Since $x$ has no pole over the
finite $t$-line, it is integral over $k[t]$. Write its monic minimal
polynomial over $k(t)$ as
\[
 p(t,W)=W^\ell+\sum_{i<\ell}p_i(t)W^i,\qquad p_i\in k[t].
\]
Writing $x=A/B$ in the original affine coordinates, we have
\[
 p(t,W)\mid
 \operatorname{Res}_{X_2}\bigl(f(t-jX_2,X_2),
                   (A-WB)(t-jX_2,X_2)\bigr).
\]
The resultant is nonzero since $B$ does not vanish identically
on the curve. Its determinant gives degree and coefficient heights
at most $P_s$. The same bounds hold for $p$ after enlarging $P_s$.
Write the resultant as $R=pQ$. Substitution of $W=t^{1+\deg_{\rm tot}R}$
preserves all three coefficient lists up to zeros. With $D_0$ the
resulting degree of $R$, the coefficient bounds for both factors and
multiplicativity of Mahler measure give at each infinite place
\[
 \|p\|_v\|Q\|_v\le 2^{D_0} M_v(R)\le 2^{D_0}\sqrt{D_0+1}\,\|R\|_v .
\]
At finite places the maximum coefficient norm is multiplicative.
Summing with the usual weights bounds $h_{\rm proj}(p)+h_{\rm proj}(Q)$
by $h_{\rm proj}(R)+O(D_0+1)$. Now $h_{\rm proj}(Q)\ge0$ by the product
formula, and the coefficient $1$ of $W^\ell$ fixes the scale of $p$.

Let $D$ be the product of the positive leading coefficients of the
primitive minimal polynomials of all nonzero coefficients $\gamma$
of $p$ and $g$. Then $D\gamma$ is integral and
\[
 \log D\le [k:\Q]\sum_\gamma h(\gamma)\le P_s .
\]
For integral $t$, $D^\ell p(t,W/D)$ is monic with integral
coefficients, so $Dx$ is integral. The change
$(x,y)\mapsto(D^2x,D^3y)$ replaces $(a,b,c)$ by
$(D^2a,D^4b,D^6c)$. Hence both new coordinates are algebraic
integers at every smooth integral point where the map is defined.
Retain the notation~\eqref{low:cubic} and $x=A/B$ after scaling.
The data needed for recovery satisfy
\[
 \max\{\deg A,\deg B\}\le m,\qquad
 \max_{\gamma\text{ coefficient of } A,B,g} h(\gamma)\le P_s .
\]
The exceptional points with $B=0$ have coordinate heights at most
$P_s$ by elimination against $f$ and are covered by the initial search.

Let $K\subseteq k$ be generated by the coefficients of $g$ and
of the forms defining both scaled coordinates. Put
$q=[K:\Q]\le d$. After clearing denominators as above, take an
integral linear combination $\eta$ of the resulting generators
that separates the $q$ embeddings. Coefficients in $\{0,\ldots,q^2\}$
suffice, since each pair of embeddings excludes one hyperplane.
Thus $K=\Q(\eta)$ and $h(\eta)\le P_s$. The discriminant of the
power basis bounds the field discriminant by
\[
 \log|\Disc K|
 \le 2\sum_{i<j}\log|\eta_i-\eta_j|
 \le q(q-1)(\log 2+2h(\eta))\le P_s ,
\]
where $\eta_i$ are the conjugates of $\eta$.

At the points under consideration $x,y$ belong to the ring of
integers $\cO_K$. Apply B\'erczes, Evertse and Gy\H{o}ry~\cite[Theorem~2.2]{BEG}
with only the infinite places in $S$. For a monic cubic, writing
$H_g=h(a)+h(b)+h(c)$ and using $\#S\le q$ gives
\[
 \log\max\{2,h(x),h(y)\}
 \ll q\log(2q)+\log|\Disc K|+qH_g\le P_s .
\]
In particular $h(x),h(y)\le 2^{P_s}$. We next use this bound to
limit the search without enumerating all coordinates of that height.

\subsection{Enumerating elements of small norm}

Schmidt's version of Siegel's argument~\cite[\S4, pp.~43--45]{Schmidt}
uses sums and differences of square roots to obtain a unit equation
and hence a height bound. We already have the height bound. We
enumerate one difference because its norm is small and it determines $x$.

Let $e_1,e_2,e_3$ be the roots of $g$. For $x=e_i$ we need only
the splitting field $L=K(e_1,e_2,e_3)$ and can skip the lattice
search. Otherwise take $z_i^2=x-e_i$ for
$i=1,2$ and put
\[
 L=K(e_1,e_2,e_3,z_1,z_2),\qquad
 n=[L:\Q]\le 6\cdot 2^2q,\qquad \alpha=z_1-z_2 .
\]
The splitting field has degree at most six over $K$, and two square
roots suffice since $z_3=y/(z_1z_2)$. The $e_i$ are algebraic integers
of height at most $P_s$ by the root bound. Thus $\alpha$ is integral
and $h(\alpha)\le h(z_1)+h(z_2)+\log 2\le 2^{P_s}$.
The identity $\alpha(z_1+z_2)=e_2-e_1\ne0$ gives
\begin{equation}\label{low:recover}
 \begin{aligned}
 \log|\Norm_{L/\Q}\alpha|
 &\le\log|\Norm_{L/\Q}(e_2-e_1)|\le n h(e_2-e_1)\le P_s,\\
 x&=e_1+\frac14\left(\alpha+\frac{e_2-e_1}{\alpha}\right)^2 .
 \end{aligned}
\end{equation}
The inequality uses divisibility in $\cO_L$. Adding $\alpha$ and
$(e_2-e_1)/\alpha$ gives $2z_1$, which yields the second identity.

The field $L$ plays the role of $M$ in~\cite[(4.3)--(4.5)]{Schmidt}.
Although $L$ depends on the unknown point, the cubic controls which
primes can ramify. Outside primes over
$2\Disc(g)$ the splitting field is unramified over $K$ and the
$e_i$ remain distinct modulo each prime $\mathfrak p$. Hence at
most one $x-e_i$ has positive valuation. Since
\[
 \sum_{i=1}^3 v_{\mathfrak p}(x-e_i)=2v_{\mathfrak p}(y),
\]
each valuation is even. Removing a square locally leaves a unit,
whose square root gives an unramified extension in odd residue
characteristic. Consequently every ramified rational prime divides
\[
 R_L=|\Disc K|\cdot|\Norm_{K/\Q}(2\Disc(g))|,\qquad \log R_L\le P_s.
\]
The local different bound~\cite[(4.12)]{Conrad} gives
$v_p(\Disc L)\le n(1+\log_p n)$. Summing over $p\mid R_L$ yields
\[
 \log|\Disc L|\le n(1+\log_2 n)\log R_L\le P_s .
\]

We use this discriminant bound to find a defining polynomial for
$L$ of polynomial bit length.
Embed $\cO_L$ in $\R^n$ using the real embeddings and the real and
imaginary parts of one embedding per complex pair. With $r_2$ such
pairs, the lattice has covolume $2^{-r_2}\sqrt{|\Disc L|}$.
Let $\lambda_j$
be the smallest radius of a ball about zero containing $j$ linearly
independent lattice vectors. Every nonzero algebraic integer has
absolute norm at least one, so $\lambda_1\ge1$. Minkowski's second
theorem~\cite[Theorem~2]{Verstraete} for the unit ball $B_n$ gives
\[
 \lambda_n\le\prod_{j=1}^n\lambda_j
 \le\frac{2^n\sqrt{|\Disc L|}}{\operatorname{vol}(B_n)}
 \le n^{n/2}\sqrt{|\Disc L|},
\]
using the cube $[-1/\sqrt n,1/\sqrt n]^n\subset B_n$.
As for $\eta$, a combination of these independent integers with
coefficients in $\{0,\ldots,n^2\}$ gives a primitive element $\theta$.
Its conjugates have absolute value at most $n^3\lambda_n$, so its
monic minimal polynomial $p_\theta$ has polynomial bit length.

For each root $e_i$ and each coefficient of $A,B$, write the
element as $\xi=\sum_{j=0}^{n-1}c_j\theta^j$ in the power basis.
The $n$ embeddings give
the Vandermonde system
\[
 \sum_{j=0}^{n-1}\sigma(\theta)^j c_j=\sigma(\xi)
 \qquad(\sigma:L\hookrightarrow\C).
\]
Its entries have polynomial height, so the ratios of determinants
give $h(c_j)\le P_s$. Since $c_j\in\Q$, this bounds their bit lengths.
We may therefore enumerate $p_\theta$ and all these coordinates in
single exponential time, testing irreducibility of $p_\theta$ by~\cite{LLL}.

Fieker, Jurk and Pohst~\cite[\S\S3--6]{FJP} use weighted ellipsoids
to solve norm equations up to multiplication by units. Here a unit
can change $x$ in~\eqref{low:recover}. We cover all allowed sizes
of the conjugates of $\alpha$ without computing a system of units.

For a candidate field let $M=|\Disc(p_\theta)|$. This is the
absolute determinant of the trace matrix with entries
$\operatorname{Tr}_{L/\Q}(\theta^{i+j})$ for $0\le i,j<n$.
Pairing an algebraic integer with the powers of $\theta$ gives
integral traces. Cramer's rule therefore gives
\[
 \cO_L\subseteq\Lambda=M^{-1}\Z[\theta],\qquad \log M\le P_s.
\]
For the embeddings $\sigma_i$ used in $\R^n$ put $d_i=1$ at a real
place and $d_i=2$ at a complex place. Record the sizes by
$t_i=\ceil{\log_2|\sigma_i\alpha|}$. Since $h(\alpha^{-1})=h(\alpha)$,
\[
 \begin{aligned}
 |t_i|&\le 1+n h(\alpha)/\log 2\le T,\qquad T=2^{P_s},\\
 \sum_i d_i t_i&\le n+\log_2|\Norm_{L/\Q}\alpha|\le P_s .
 \end{aligned}
\]
There are at most $(2T+1)^n$ tuples to try. The first bound limits
their number. The second keeps the lattice points separated after
rescaling.

For each such tuple multiply the coordinates at $\sigma_i$ by
$2^{-t_i}$, using the same factor for both parts of a complex
coordinate. Write $\|\beta\|_t$ for the resulting Euclidean length.
Then $\|\alpha\|_t\le\sqrt n$. For $0\ne\beta\in\Lambda$ we have
$M\beta\in\cO_L$ and hence
\[
 \|\beta\|_t^n
 \ge\prod_i(2^{-t_i}|\sigma_i\beta|)^{d_i}
 =2^{-\sum_i d_i t_i}|\Norm_{L/\Q}\beta|
 \ge 2^{-\sum_i d_i t_i}M^{-n}.
\]
Thus every nonzero vector has length at least $2^{-P_s}$.

Let $V$ be the unscaled real basis matrix with columns given by
$\theta^j/M$, $0\le j<n$, and let $U$ be its scaled version.
The Vandermonde determinant gives
$|\det V|=2^{-r_2}M^{1/2-n}$. The root bound and the cofactor
formula therefore give
\[
 \max\{\|V\|,\|V^{-1}\|\}\le 2^{P_s},\qquad
 \max\{\|U\|,\|U^{-1}\|\}\le 2^{T+P_s}
\]
in the Euclidean operator norm. Compute a dyadic matrix $\widetilde U$
with $\|\widetilde U-U\|\le 2^{-T-P_s-1}$. It suffices to approximate
$V$ to operator norm error $2^{-2T-P_s-1}$ before scaling. Root
refinement~\cite[Theorem~5]{MSW} and evaluation of the powers require
only $O(T+P_s)$ bits of precision by the root bound. For every vector $c$,
\[
 \|(\widetilde U-U)c\|
 \le\|\widetilde U-U\|\,\|U^{-1}\|\,\|Uc\|\le\tfrac12\|Uc\|.
\]
Thus the ball of radius $2\sqrt n$ in $\widetilde U\Z^n$ contains
the image of $\alpha$, and its lattice has shortest length at least
$2^{-P_s-1}$.

Clear a common denominator, apply LLL reduction~\cite{LLL}, and
undo the common scaling. Let $b_1,\ldots,b_n$ be the reduced basis
and $b_j^*$ its Gram--Schmidt orthogonalization. The LLL inequalities
give $\|b_j^*\|\ge 2^{-(j-1)/2}\|b_1\|$. Enumerate
$\sum_j m_jb_j$ in the ball, starting with $m_n$. Projecting onto
$b_j^*$ after fixing the later coefficients gives
\[
 \left|m_j+\sum_{k>j}\mu_{kj}m_k\right|
 \le\frac{2\sqrt n}{\|b_j^*\|},\qquad
 \mu_{kj}=\frac{\langle b_k,b_j^*\rangle}{\|b_j^*\|^2}.
\]
There are at most $1+4\sqrt n/\|b_j^*\|\le 2^{P_s}$ choices at
each of $n\le24d$ levels. Since $|\mu_{kj}|\le1/2$, back substitution
also bounds the bit lengths of partial choices by $P_s$.
LLL and the exact rational computations take polynomial time in
their operand lengths, which are at most single exponential in $s$.
The integral change of basis returns each candidate in $\Lambda$.

\begin{proof}[Proof of Theorem~\ref{low:decision}]
In the genus-one search try $x=e_i$ and the values of $x$ recovered
from nonzero candidates $\alpha$ by~\eqref{low:recover}. Write
\[
 A-xB=\sum_{j=0}^{n-1}G_j(X_1,X_2)\theta^j,\qquad
 G_j\in\Q[X_1,X_2].
\]
At a rational preimage all $G_j$ vanish. Choose a $G_j$ coprime
to $f$, discarding the candidate if none exists. For the true data
such a component exists since $f$ is absolutely irreducible and
$A/B$ is nonconstant on the curve. The two resultants
$\operatorname{Res}_{X_i}(f,G_j)$, $i=1,2$, give univariate
equations of degree at most $dm$. Find their integral roots by
rational factorization~\cite{LLL} and test all pairs on $f$.
These operations take polynomial time in the degrees and coefficient
bit lengths, hence single exponential time in $s$.

Run both searches, together with the initial tests for lines and
points of polynomial bit length. Bound every enumeration by the
respective degree, height and bit estimates above. Invalid data may
be discarded as soon as any of these bounds fails. Acceptance requires
either a direct check of an integral zero or the verified divisibility
and linear or quadratic decision in the rational parametrization.
Both imply existence on the original curve, independently of its genus.
For an absolutely irreducible curve of genus at most one with an
integral point, at least one of the searches contains the data just
constructed. The bounds in each search are uniform in the degree,
which proves the theorem.
\end{proof}

\clearpage
\section{The decision algorithm}\label{sec:decision}

Algorithm~\ref{alg:decision} uses two searches for each irreducible
factor. Neither requires a test of absolute irreducibility or a genus
computation. The proof shows that a single absolute exponent $A_2$
suffices for all inputs.

\begin{algorithm}[H]
\caption{Deciding the existence of an integral zero}
\label{alg:decision}
\small
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\begin{algorithmic}[1]
  \Require $F(X,Y)\in\Z[X,Y]$ of dense length $s=s(F)$.
  \State \textbf{if} $F=0$ \textbf{then} \Return \textsc{Yes}
  \State \textbf{if} $F$ is a nonzero constant \textbf{then} \Return \textsc{No}
  \State $F_{\rm prim}\gets F/\gcd_{i+j\le d}|a_{ij}|$
  \State Factor $F_{\rm prim}=\pm\prod_{i=1}^r f_i^{e_i}$ over $\Q$ with primitive $f_i\in\Z[X,Y]$.
  \State $L_{\rm bit}\gets (2+s)^{A_2}$
  \For{$i=1,\ldots,r$}
    \State \textbf{Search 1.} Bounded enumeration.
    \ForAll{$(x,y)\in\Z^2$ with each coordinate of bit length at most $L_{\rm bit}$}
      \If{$f_i(x,y)=0$}
        \State \Return \textsc{Yes}
      \EndIf
    \EndFor
    \State \textbf{Search 2.} Run the low-genus algorithm of Theorem~\ref{low:decision} on $f_i$.
    \If{the procedure returns \textsc{Yes}}
      \State \Return \textsc{Yes}
    \EndIf
  \EndFor
  \State \Return \textsc{No}
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:decision}]
Accept the zero polynomial and reject nonzero constants. For $d\ge1$,
the bounds following~\eqref{eq:length} give $O(s)$ coefficients
of $O(s)$ bits each.
The classical Euclidean algorithm takes $O(s^2)$ bit operations per
gcd of two $O(s)$-bit integers. Computing the content
$\gcd_{i+j\le d}|a_{ij}|$ by successive gcds and dividing it out
therefore costs $O(s^3)$ bit operations.
This preserves the zeros and does not increase any $|a_{ij}|$.
Write $F_{\rm prim}$ for the primitive part and retain $s=s(F)$.

To bound the cost of factoring $F_{\rm prim}$ over $\Q$, we first
bound the coefficients of any primitive divisor $G$. Put
\[
  \widetilde F(t)=F_{\rm prim}(t,t^{2d+1}),\qquad \deg\widetilde F\le d(2d+1)=O(s).
\]
The exponent $i+(2d+1)j$ of the image of $X^iY^j$ determines $i$
modulo $2d+1$, hence $i$ itself since $0\le i\le d$, and then $j$.
Thus distinct monomials remain distinct.

By Gauss's lemma, $F_{\rm prim}=GH$ with $H\in\Z[X,Y]$. Hence
\[
  \widetilde G(t)=G(t,t^{2d+1})=b_m\prod_{\nu=1}^m(t-\alpha_\nu)
  \quad\text{divides }\widetilde F(t)\text{ in }\Z[t].
\]
Since $b_m$ divides the leading coefficient of $\widetilde F$, we have $|b_m|\le 2^s$.
Each $\alpha_\nu$ is a root of $\widetilde F$, so Cauchy's bound gives
$|\alpha_\nu|\le 1+2^s$.

Expanding the product and using $m\le\deg\widetilde F=O(s)$ gives, for
$0\le k\le m$,
\[
  |b_{m-k}|
  \le |b_m|\binom{m}{k}(1+2^s)^k
  \le 2^{s+m}(1+2^s)^m
  \le 2^{O(s^2)}.
\]
Every coefficient of $G$ occurs in $\widetilde G$. With $O(s)$ coefficients
of $O(s^2)$ bits each, $G$ has dense length $s(G)=O(s^3)$.

Enumerate the $2^{O(s^3)}$ candidate pairs of positive-degree factors,
checking each product in polynomial time. Repeat on both factors
after each split, using the same bounds since all factors divide $F_{\rm prim}$.
With at most $d-1$ splits and $d$ irreducible factors, the total cost
is $2^{O(s^3)}$ bit operations.

We now show that bounded enumeration suffices in two cases.
Fix a factor $f=f_i$ from Algorithm~\ref{alg:decision}. Suppose first that it
splits over $\overline{\Q}$ as $f=\prod_{j=1}^q\varphi_j$ with $q\ge2$
absolutely irreducible factors. The Galois group acts transitively
on the components since $f$ is irreducible over $\Q$. It fixes every
rational point $P$ of $f=0$, so $P$ lies on all the components.
Write $\nabla f=(f_X,f_Y)$, where $f_X=\partial f/\partial X$
and $f_Y=\partial f/\partial Y$. By the product rule,
\[
  \varphi_j(P)=0\ \text{for all }j
  \quad\Longrightarrow\quad
  \nabla f(P)=\sum_{j=1}^q\nabla\varphi_j(P)\prod_{k\ne j}\varphi_k(P)=0.
\]
Thus every integral point is singular. We make the elimination
argument of Section~\ref{sec:labels} explicit here. If $f$ depends
on only one variable, it has no rational root since it is irreducible
over $\Q$ of degree at least two. We may therefore assume that $f$
depends on both variables and work in the original coordinates.

To bound $x$, view $f$ as a polynomial in $Y$ over $\Q(X)$.
It remains irreducible by Gauss's lemma, and $f_Y$ is nonzero
of smaller $Y$-degree. Thus the two polynomials have no common
factor of positive $Y$-degree. By the resultant criterion,
\[
  \gcd_{\Q(X)[Y]}(f,f_Y)=1
  \quad\Longrightarrow\quad
  R_X(X)=\operatorname{Res}_Y(f,f_Y)\ne 0.
\]
Likewise $R_Y(Y)=\operatorname{Res}_X(f,f_X)\ne 0$. At a singular
point $(x,y)$, the polynomials $f(x,Y)$ and $f_Y(x,Y)$ both vanish
at $Y=y$, and similarly with $X$ and $Y$ interchanged. Thus
\[
  R_X(x)=0,\qquad R_Y(y)=0.
\]

For $R\in\{R_X,R_Y\}$, the Sylvester matrix has order $n_R\le 2d$.
Its entries are univariate polynomials of degree at most $d$ with
coefficients bounded in absolute value by $M_R=2^{O(s^2)}$, by the
factor bound above and the fact that differentiation multiplies
coefficients by at most $d$. Each of the $n_R!$ determinant terms is
a product of $n_R$ entries, each with at most $d+1$ coefficients. Hence
\[
  \deg R\le n_R d=O(s),\qquad
  \|R\|_\infty\le n_R!(d+1)^{n_R} M_R^{n_R}\le 2^{O(s^{5/2})}.
\]
Here $\|R\|_\infty$ is the largest absolute coefficient, and we used
$n_R=O(\sqrt{s})$. Both resultants have integer coefficients, so
Cauchy's root bound gives
\[
  \max\{|x|,|y|\}\le 1+\max\{\|R_X\|_\infty,\|R_Y\|_\infty\}
  \le 2^{O(s^{5/2})}.
\]
Thus $O(s^{5/2})$ bits suffice for each coordinate. The algorithm
uses only this bound.

Suppose instead that $f$ is absolutely irreducible of genus at least two.
Theorem~\ref{thm:height} gives, for every integral zero $(x,y)$,
\[
  \log\max\{1,|x|,|y|\}
  =\max\{h(x),h(y)\}\le (2+s(f))^A=(2+s)^{O(1)}.
\]
As $s(f)=O(s^3)$, one bound $L_{\rm bit}=(2+s)^{A_2}$ with $A_2$ absolute
suffices for the bit length of each coordinate in both cases.

For nonconstant $F$, Algorithm~\ref{alg:decision} accepts as soon as
either search succeeds on a factor $f$. Such a success implies an
integral zero of $F$. Conversely, any such
zero lies on some factor $f$. The first test covers the two cases
above and the second covers genera zero and one by
Theorem~\ref{low:decision}.

The first search makes at most $(2^{L_{\rm bit}+1}+1)^2=2^{O(L_{\rm bit})}$ evaluations, each
of polynomial bit cost. The second takes $2^{s(f)^{O(1)}}=2^{s^{O(1)}}$
bit operations. Including factorization and summing over at most $d$
factors gives the asserted bound.
\end{proof}

\section*{Acknowledgments}
This work is supported in part by the Smale Institute.

We used UniMath, an AI agent for mathematics powered by
\mbox{GPT-6.3}, to explore possible proofs and assist with
mathematical reasoning. UniMath is based on a modified version
of \href{https://arxiv.org/abs/2607.06447}{Danus}, which was
developed by Bin Dong's group at Peking University.

\clearpage
\appendix
\section{Differences from the Lean formalization}\label{app:lean}

\emph{Section~\ref{sec:input}.}
In Proposition~\ref{input:obstruction} we specialize~\cite{OAI} to
Witt length two. The following upper bounds suffice.
\[
 \begin{array}{lcc}
 &\text{Paper}&\text{Lean}\\
 \text{Interpolation size }m\nu &48q/\sigma&17q/\sigma\\
 \text{Height per expansion step}&138240qL/\sigma&3060qL/\sigma\\
 \text{Height per corrected layer}&R^5qe^{-369\mathcal X}H&
 104qe^{-369\mathcal X}H
 \end{array}
\]
Lean uses ten moves per step and requires
$k\ge 306000e^{L_+/32}/((\sqrt{r_0}-1)\gamma\zeta)$.
Both sets of estimates give the bounds $\zeta TH/4$ and
$e^{-200\mathcal X}TH$. For the last comparison we take a limit.
Lean chooses one sufficiently large admissible prime~$p$.

\emph{Sections~\ref{sec:model}--\ref{sec:bundle}.}
Lean uses resultants to bound the heights of the series coefficients
in Lemma~\ref{model:forms} by $(2+s+j)^{O(1)}$. The bound $(1+j)P_s$
from~\cite{BB} is linear in $j$. Both suffice for the truncations used.
For~\eqref{model:bezout} our characteristic polynomial and the expansion
of cubes in Lean both give $\log G_*\le P_s$.
In~\eqref{eq:slope-room} the normal bundle filtration gives a loss of
$26j(g-1)$. Lean uses generic generators of $\cN^\vee(8)$ and loses
$8Dj=48j(g-1)$. The coefficients of $p$, $0.57$ and $0.46$, remain positive.

\emph{Sections~\ref{sec:local}--\ref{sec:certificates}.}
Lean proves~\eqref{eq:top-form} by differentials without passing
to fibers, clears $\Lambda^{NT}$ before coefficient extraction
in~\eqref{eq:product} and takes $C=1$ in $j_0!M_{\rm tab}^{Cj_0}$.
Counting exponents in boxes gives the same bounds $P_sT^{f+4}$
and $P_sT^4$ for the rows and the common coefficient space.
Lean finds enough primes in~\eqref{eq:prime} with $\log\ell\in[A,4A]\subset[A,B']$.
Lean constructs $G$ directly over $\F_p$ in Proposition~\ref{prop:certificate}.
Our descent uses only linear equations over $\F_p$.

\emph{Sections~10.1--10.2.}
The anticanonical conic gives forms of degree $d$ directly.
For $d\ge3$ Lean passes through a nodal plane model and cancels
common factors after composition. Both constructions cover every
smooth integral point with a single triple of polynomial bit length.
Lean allows $0<|C(u,v)|\le |R|$ and checks divisibility of both
numerators. It uses norm equations for the quadratic case treated
here by~\cite{Lagarias} and bounds $H_F,R_*$ by a common power of two. Its grid search
and bisection for Thue roots preserve the single exponential bound.

\emph{Sections~10.3--10.4.}
We bound the height of $p(t,W)$ by factoring a resultant. Lean uses
$\deg_t p_i\le2(\ell-i)$ and minors. It searches a box containing the
lattice points in the ball and tests membership exactly.
It takes resultants before extracting
rational components and finds integer roots by signs of forward
differences and bisection. True preimages survive either order,
and candidates are checked on $f$.

\emph{Section~\ref{sec:decision}.}
At singular points $2^{10s(f)^2}$ in Lean and $2^{O(s^{5/2})}$
here both give polynomial bit length since $s(f)=O(s^3)$.
Lean runs Search~1 once on $F$ since all factors use the same box
and a product vanishes exactly when some factor does.

\end{document}